\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.85cm,bottom=2.85cm,left=3.05cm,right=3.05cm,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\IfFileExists{infwarerr.sty}{}{\expandafter\def\csname ver@epstopdf-base.sty\endcsname{}}
\usepackage{amsmath,amsthm,array,tabularx,longtable,graphicx,url}
\usepackage{stix2}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{11pt plus 3pt minus 2pt}%
  \setlength{\belowdisplayskip}{11pt plus 3pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{7pt plus 2pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{9pt plus 2pt minus 1pt}%
}
\makeatletter
\let\orig@itemize\itemize
\def\itemize{\orig@itemize\setlength{\itemsep}{4pt plus 1pt}\setlength{\topsep}{8pt plus 2pt}}
\let\orig@enumerate\enumerate
\def\enumerate{\orig@enumerate\setlength{\itemsep}{4pt plus 1pt}\setlength{\topsep}{8pt plus 2pt}}

\def\section{\@startsection{section}{1}%
  \z@{2.2\linespacing\@plus\linespacing}{1.0\linespacing}%
  {\normalfont\large\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{1.5\linespacing\@plus.5\linespacing}{0.55\linespacing}%
  {\normalfont\normalsize\bfseries}}
\def\subsubsection{\@startsection{subsubsection}{3}%
  \z@{1.1\linespacing\@plus.4\linespacing}{0.35\linespacing}%
  {\normalfont\normalsize\itshape}}

\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}%
  \normalfont\topsep10\p@\@plus3\p@\relax
  \trivlist
  \item[\hskip\labelsep\itshape #1\@addpunct{.}]\ignorespaces
}{%
  \popQED\endtrivlist\addvspace{6pt plus 2pt}%
}

\def\@settitle{\begin{center}\baselineskip17pt\Large\bfseries
  \@title\end{center}}
\def\@setauthors{\begin{center}\vspace{12pt}\normalsize\scshape
  Lucas Duchet-Annez\end{center}}
\makeatother

\newcommand{\toprule}{\noalign{\hrule height 0.9pt}\noalign{\vskip 4pt}}
\newcommand{\midrule}{\noalign{\vskip 3pt}\noalign{\hrule height 0.45pt}\noalign{\vskip 4pt}}
\newcommand{\bottomrule}{\noalign{\vskip 3pt}\noalign{\hrule height 0.9pt}}

\newcommand{\secguide}[1]{%
  \par\medskip\noindent{\small\emph{#1}}\par\bigskip\noindent\ignorespaces}

\newcommand{\partbanner}[4]{%
  \clearpage
  \thispagestyle{plain}
  \vspace*{2.6em}
  \begin{center}
    {\footnotesize\textsc{#1}}\\[8pt]
    {\Large\bfseries #2}\\[12pt]
    \rule{0.35\textwidth}{0.5pt}\\[12pt]
    \begin{minipage}{0.82\textwidth}\centering\small\itshape #4\end{minipage}
  \end{center}
  \vspace{2.2em}
  \addcontentsline{toc}{part}{#1.\enspace #3}
}

\newtheoremstyle{plainopen}
  {12pt plus 3pt minus 2pt}% Space above
  {11pt plus 3pt minus 2pt}% Space below
  {\itshape}% Body font
  {}% Indent
  {\bfseries}% Head font
  {.}% Punctuation
  {0.6em}% Space after head
  {}% Head spec
\newtheoremstyle{defopen}
  {12pt plus 3pt minus 2pt}% Space above
  {11pt plus 3pt minus 2pt}% Space below
  {\normalfont}% Body font
  {}% Indent
  {\bfseries}% Head font
  {.}% Punctuation
  {0.6em}% Space after head
  {}% Head spec

\theoremstyle{plainopen}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{defopen}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}

\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathbf A}

\newcommand{\Gm}{\mathbf G_m}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}

\newcommand{\cA}{\mathcal A}

\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\cN}{\mathcal N}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Spf}{\operatorname{Spf}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}

\newcommand{\Fin}{\operatorname{Fin}}
\newcommand{\FLC}{\operatorname{FLC}}
\newcommand{\FEt}{\operatorname{FEt}}
\newcommand{\Frob}{\operatorname{Fr}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\crys}{\mathrm{crys}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\nr}{\mathrm{nr}}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\fppf}{\mathrm{fppf}}

\newcommand{\coker}{\operatorname{coker}}

\begin{document}

\title[Primitive Witness Descent and Linear Frobenius on Ordered Planes]{Primitive Witness Descent, Relative Modifications, and Linear Frobenius on Ordered Rank-Two Planes}
\author{Lucas Duchet-Annez}
\thanks{ORCID: \texttt{0009-0000-3038-308X}}
\date{December 2026}

\begin{abstract}
We establish two complementary sets of results in the local and relative arithmetic geometry of multi-leg rank-two modifications over $R = \Z[1/23]$ and $R[1/6] = \Z[1/138]$.

In Part~I, we construct a simplicial presentation $C_\bullet(I)$ of primitive arithmetic positions by independent witness algebras $D$ over the free $\delta$-algebra $F$. We prove that $D/F$ is flat, that the marked quotients $C/Y_i$ are normal flat domains whose finite \'etale covers descend to $R$, and that $C_\bullet(I)$ presents cartesian families over scalar tuples with closed scalar repetition $D \otimes_F D$ and commuting slot automorphisms. Across primes and marked Cartier equations, a two-step Beauville--Laszlo patching theorem glues finite projectives over $H[1/m]$, $\widehat H_p$, and the Bhatt--Scholze perfect-prism Fontaine completions $W(\widehat{(H/p)}_{\bar f_p})$, transported cleanly by slot pullback on cartesian families. By contrast, we prove a fixed-fibre collision obstruction showing that no automorphism of every fixed ambient ring can move coincident ideals independently. We refine the finite-cover calculation of our earlier ringed position topos to the coherent small-germ observation site, recovering $\Fin_{\mathrm{cont}}(\Pi^I)$ globally and on both distinct-section and disjoint-orbit opens, and we classify integral rank-two modification jets without a splitting via polynomial operator triples $(Q,T,b)$, exhibiting a flat family whose modification admits no ordered elementary factorization even faithfully flat locally.

In Part~II, we examine what linear Frobenius data are determined by an ordered rank-two modification record. Over $\Z[1/138]$, an oriented plane $V$ with four ordered pairwise transverse lines defines a $\mu_2$-twisted smooth elliptic scheme $E_P = P \times^{\mu_2} E$ with central action $[-1]$ and a functorial volume-preserving de~Rham identification taking the Hodge line to the first direction. On the crystalline prism $(\Z_5,(5))$ at cross-ratio $t=2$, comparing $z^2 = w(w-1)(w-2)$ with its quadratic twist by $-23$ (corrected on eigenlines to preserve the alternating pairing and lifted canonically via Serre--Tate) proves a polarized sign obstruction: complete submodule-history transport, determinant, polarization, Hodge line, connection, and central $[-1]$ fail to determine the integral Frobenius plane, whereas matching determinant and three punctured source lines leaves at most a common sign $\pm 1$. In response, we construct from a Laurent cocycle on $E_P$ in characteristic $p \ge 5$ an explicit linear transport $\Frob^*(V/L_1) \to V$ with subbundle image surviving every supersingular point, whose projection scalar $[w^{p-1}]f^{(p-1)/2}$ separates the two signs at $p=5, t=2$. Over $p$-adically complete smooth formal bases with Frobenius lift $\varphi$, crystalline evaluation lifts this to a functorial filtered polarized $F$-crystal on $V$; when $\varphi$ is finite faithfully flat, the untwisted prismatic module $H^1_\Delta$ identifies canonically with $C + p^{-1}L_1 \subset C[1/p]$, carries a unimodular pairing, and fails in general to be preserved by the Gauss--Manin connection. We delineate the exact scope of these constructions and do not claim general absolute shtukas, universal closing recovery, or reciprocity.
\end{abstract}

\maketitle

\clearpage
{\linespread{1.04}\selectfont\tableofcontents}
\clearpage

% ============================================================================
\section{Introduction}
% ============================================================================

\secguide{This introductory section states the guiding questions, summarizes the main theorems (Theorems~A--F), clarifies the precise relationship to earlier publications in this series, and fixes the standing notation and observation conventions used throughout.}

\subsection{The problem and the two-part architecture}

In the search for arithmetic analogues of Drinfeld shtukas over open subschemes of $\Spec\Z$, two structural problems arise immediately once one moves beyond a single characteristic-$p$ place and beyond purely topological finite covers:
\begin{enumerate}
  \item \emph{Relative multi-leg geometry and integral patching.} How does one present tuples of primitive arithmetic Cartier equations $y_1,\dots,y_r$ (each regular, noninvertible, and satisfying $(p,y_i,\delta_p y_i)=H$ at every retained prime $p$) so that finite projective modifications patch integrally across primes and marked powers, scalar repetition is closed without restricting supply morphisms, independent commuting advances act on the entire patching diagram, and the observed finite local systems still calculate the full product $\Fin_{\mathrm{cont}}(\Pi^I)$? At the same time, why must independent motion act by \emph{pullback on cartesian families} rather than by automorphisms of an arbitrary fixed ambient ring?
  \item \emph{From ordered submodule histories to linear Frobenius.} Suppose a rank-two modification history over an oriented plane $V$ supplies four ordered pairwise transverse directions $L_1,L_2,L_3,L_4$. How much of an integral Frobenius operator is determined by the complete submodule history, determinant, polarization, Hodge line, and central negation? When those data fail to fix the sign of Frobenius, what linear Frobenius transport \emph{is} canonically produced by the ordered configuration, does it survive supersingular vanishing, and how do its crystalline and untwisted prismatic lattices compare?
\end{enumerate}

This paper resolves both questions in a self-contained, two-part development. Part~I constructs the relative simplicial primitive-witness presentation, proves the two-step Beauville--Laszlo integral patching theorem and the fixed-fibre collision obstruction, develops the coherent small-germ observation topos, and classifies integral operator jets without assuming a splitting. Part~II constructs the signed elliptic scheme $E_P$ on oriented four-line configurations over $\Z[1/138]$, proves the polarized sign obstruction at $p=5, t=2$ together with its converse three-line rigidity, and answers the obstruction constructively via a Laurent-cocycle linear Frobenius transport $\Frob^*(V/L_1) \to V$ that lifts integrally to a filtered polarized $F$-crystal and an explicit untwisted prismatic lattice $C + p^{-1}L_1$.

\begin{figure}[htbp]
  \centering
  \setlength{\unitlength}{1bp}%
  \begin{picture}(420,240)(0,0)
    \put(0,0){\includegraphics{figures/fig_architecture.pdf}}
    % Band titles: Top band y_svg in [6..96], title at y_svg=16 -> y_tex=224
    % Bottom band y_svg in [122..236], title at y_svg=135 -> y_tex=105
    \put(210,224){\makebox(0,0){\scriptsize\textsc{Part I: Relative Arithmetic Positions, Witness Descent, and Operator Jets}}}
    \put(210,105){\makebox(0,0){\scriptsize\textsc{Part II: The Polarized Sign Obstruction and Linear Frobenius on Ordered Planes}}}
    % Top Box 1: cx=71, y_svg in [26..86] -> y_tex in [154..214] (cy=184)
    \put(71,201){\makebox(0,0){\footnotesize\textbf{Primitive Witnesses} (\S 2)}}
    \put(71,184){\makebox(0,0){\scriptsize $F \to D$ flat, $C/Y_i$ normal}}
    \put(71,168){\makebox(0,0){\scriptsize $\pi = p, -2 \implies \FEt(R)$}}
    % Top Box 2: cx=210
    \put(210,201){\makebox(0,0){\footnotesize\textbf{Small-Germ Covers} (\S 3)}}
    \put(210,184){\makebox(0,0){\scriptsize $\FLC(\mathbf Y_I^{\sm}) \simeq \Fin_{\mathrm{cont}}(\Pi^I)$}}
    \put(210,168){\makebox(0,0){\scriptsize refines \cite{DuchetAnnez2026Obs} \S 7}}
    % Top Box 3: cx=349
    \put(349,201){\makebox(0,0){\footnotesize\textbf{Patching \& Jets} (\S\S 4--5)}}
    \put(349,184){\makebox(0,0){\scriptsize 2-step B--L, $C_\bullet(I)$, $D\otimes_F D$}}
    \put(349,168){\makebox(0,0){\scriptsize $(Q,T,b)$ \& collision obs.}}
    % Bridge label cleanly above connector line y_svg=109 (y_tex=131) -> put at y_tex=137
    \put(180,137){\makebox(0,0){\scriptsize\emph{4 transverse directions + volume form}}}
    % Bot Box 1: cx=71, y_svg in [148..208] -> y_tex in [32..92] (cy=62)
    \put(71,79){\makebox(0,0){\footnotesize\textbf{Signed Curve $E_P$} (\S 6)}}
    \put(71,62){\makebox(0,0){\scriptsize $P\times^{\mu_2} E$ over $\Z[1/138]$}}
    \put(71,46){\makebox(0,0){\scriptsize $[-1]$ action, $H^1_\dR \cong V$}}
    % Bot Box 2: cx=210
    \put(210,79){\makebox(0,0){\footnotesize\textbf{Sign Obstruction} (\S 7)}}
    \put(210,62){\makebox(0,0){\scriptsize $(\Z_5,(5))$, $t=2$, $-23$-twist}}
    \put(210,46){\makebox(0,0){\scriptsize traces $\pm 2$; 3-line rigidity}}
    % Bot Box 3: cx=349
    \put(349,79){\makebox(0,0){\footnotesize\textbf{Linear Frobenius} (\S 8)}}
    \put(349,62){\makebox(0,0){\scriptsize $\Frob^*(V/L_1) \to V$ (ss.-safe)}}
    \put(349,46){\makebox(0,0){\scriptsize $F$-crystal \& $C + p^{-1}L_1$}}
    % Dashed feedback arc label cleanly below boxes: arc peak at y_svg=221 -> y_tex=19; label at y_tex=11
    \put(280,12){\makebox(0,0){\scriptsize\emph{Laurent cocycle separates signs}}}
  \end{picture}
  \caption{Logical architecture of the paper. Part~I builds the simplicial witness nerve $C_\bullet(I)$, two-step integral patching, coherent small-germ covers (refining the big-\'etale site of~\cite{DuchetAnnez2026Obs}), and unsplit operator jets $(Q,T,b)$. Part~II studies the arithmetic Frobenius data over an oriented four-line configuration: the signed elliptic scheme $E_P$, the $(\Z_5,(5))$ polarized sign obstruction, and its constructive resolution via the Laurent cocycle and untwisted prismatic lattice $C + p^{-1}L_1$.}
  \label{fig:architecture}
\end{figure}

\subsection{Statement of main results}

Fix $R = \Z[1/23]$ and $\Pi = \pi_1^\et(\Spec R, \bar\eta)$, retaining all primes except $23$ (which allows the nonabelian splitting field of $X^3 - X - 1$ of discriminant $-23$ to be unramified over $R$, while keeping $p=2$ and $p=3$ active throughout Part~I). A \emph{test algebra} is a nonzero $\Z$-torsion-free $R$-algebra $H$ equipped with a ring automorphism $\sigma$ lifting the $p$-th power map modulo every retained prime $p$, with associated $\delta$-operations $p\delta_p h = \sigma h - h^p$. A \emph{supply} equips $H$ with finitely many bilateral $\sigma$-orbits of regular nonunits $y \in H$ satisfying the primitivity condition $(p,y,\delta_p y) = H$ for all retained $p$; a \emph{marked supply} selects a tuple $(y_i)_{i\in I}$ of listed sections indexed by a finite nonempty set $I$.

\medskip
\noindent\textbf{Theorem~A (Witness flatness, normality, and small-germ arithmetic covers; \S\S\ref{sec:witnesses}--\ref{sec:small-germ}).}
\emph{Let $F$ be the free $\delta$-algebra on one bilateral orbit of $Y$, and let $D$ be the primitive witness algebra adjoining independent witness pairs $(a_p,b_p)$ and $c_p = (a_p Y + b_p \delta_p Y - 1)/p$ at every retained prime $p$. Then:}
\begin{enumerate}
  \item \emph{$D$ is flat over $F$, the $r$-witness ring in a single slot is $D^{\otimes_F r}$, and for independent slots with positive finite witness multiplicities the $R$-tensor $C$ is a flat domain over $R$ whose marked quotients $C/Y_i$ are normal flat $R$-domains with $\FEt(C/Y_i) \simeq \FEt(R)$.}
  \item \emph{In the coherent small-germ observation topos $\mathbf Y_I^{\sm}$ (built from affine small \'etale sites of $H/y_i$ with clopen $p$-fibre relative-Frobenius transport at returns, retaining all target extensions), the labelled projections induce equivalences}
  \[
    \FLC(\mathbf Y_I^{\sm}) \;\simeq\; \FLC(\mathbf U_I^{\sm}) \;\simeq\; \FLC(\mathbf V_I^{\sm}) \;\simeq\; \Fin_{\mathrm{cont}}(\Pi^I),
  \]
  \emph{where $\mathbf U_I^{\sm}$ is the open of distinct source sections and $\mathbf V_I^{\sm}$ is the open of disjoint source orbits. Source repetition is closed and restricts along the diagonal; partial transport at a length-$k$ return over $p$ fixes spectator projections and acts by $p^k$-th power on the moving separable residue.}
\end{enumerate}

\medskip
\noindent\textbf{Theorem~B (Two-step integral patching, simplicial witness descent, and the fixed-fibre collision obstruction; \S\ref{sec:patching-nerve}).}
\emph{Let $C_r(I) = \bigotimes_{i\in I,R} D^{\otimes_F (r+1)}$ be the cosimplicial nerve of primitive witness choices over an $I$-tuple of sections.}
\begin{enumerate}
  \item \emph{For every test algebra $H$ and every finite set $P$ of retained primes with $m = \prod_{p\in P} p$ and marked products $f_p = \prod_{i\in J_p} y_i^{e_i}$, finite projective modules and their morphisms glue effectively in two successive Beauville--Laszlo steps: first across $m$ between $H[1/m]$ and $\prod_{p\in P} A_p$ ($A_p = \widehat H_p = W(H/p)$), and then inside each $A_p$ across $f_p$ between $A_p[1/f_p]$ and $B_p = \widehat{(A_p)}_{f_p} = W(\widehat{(H/p)}_{\bar f_p})$. For a single active mark $y$, $B_p$ is the Bhatt--Scholze perfect-prism Fontaine ring of $B_p/(y)$ and surjects onto every integral power quotient $A_p/y^n = B_p/y^n$.}
  \item \emph{The nerve $C_\bullet(I)$ presents cartesian families on marked supplies. Its closed scalar repetition locus in degree zero is $D \otimes_F D \twoheadleftarrow D \otimes_R D$, on which forgetting a duplicate witness is inverse to duplication after descent without restricting supply morphisms. Commuting slot automorphisms $\sigma_i$ act on $C_\bullet(I)$, multiply to total shift, act by pullback on cartesian families and both patching diagrams (Witt Frobenius on the moving factor, identity on spectators), and admit simultaneous varying Witt tests via $[sx]-p$.}
  \item \emph{By contrast, no automorphism of every fixed ambient test ring can transport two marked ideals independently across a collision: on $H = W(\F_p[x^{1/p^\infty}]^\wedge_x)$ with $y = p-[x]$, the ideals $(y)$ and $(\sigma y)$ reduce modulo $p$ to $(x)$ and $(x^p)$, which have distinct orders.}
\end{enumerate}

\medskip
\noindent\textbf{Theorem~C (Integral operator jets without a splitting; \S\ref{sec:operator-jets}).}
\emph{Over any commutative ring $A$, fix a rank-two projective $A$-module $V$, $M = V[X]$, and a monic polynomial $f = \prod_{j=1}^d (X - z_j)$ with labelled repetitions. Submodules $fM \subseteq L \subseteq M$ with finite projective $A$-quotient $Q = M/L$ are classified up to isomorphism by triples $(Q,T,b)$ where $T \in \End_A(Q)$ satisfies $f(T)=0$ and $b \colon V \to Q$ is $A$-linear such that $\{T^i b(V)\}_{0 \le i < d}$ generates $Q$. Every such $L$ is locally free of rank two and commutes with arbitrary base change. It admits an ordered elementary factorization into $d$ single-graph decreases exactly when $Q$ possesses a descending subbundle flag of $d$ successive line quotients on which $T$ acts by $z_1,\dots,z_d$ in order. Even when $\det(X-T) = f$, such a flag need not exist faithfully flat locally: over $A = \Q[y,a,b]/(a,b)^2$ with $T = yI + a e_{12} + b e_{21}$ and $z_1=z_2=y$, no unimodular eigenvector of $T$ exists over any faithfully flat $A$-algebra.}

\medskip
\noindent\textbf{Theorem~D (The signed elliptic scheme and polarized sign obstruction; \S\S\ref{sec:signed-curve}--\ref{sec:sign-obstruction}).}
\emph{Work over $R[1/6] = \Z[1/138]$ on an oriented rank-two bundle $V$ equipped with four ordered pairwise transverse lines $L_1,L_2,L_3,L_4$, with $\mu_2$-torsor $P$ of adapted volume frames $(a,b,a+b)$ and cross-ratio $t$, $d = t-1$, $f(w) = d w(w-1)(w-t)$.}
\begin{enumerate}
  \item \emph{Twisting the smooth elliptic scheme $E \colon z^2 = f(w)$ by $P$ via inversion produces a principally polarized elliptic scheme $E_P = P \times^{\mu_2} E$ with central action $[-1]$ and a functorial volume-preserving isomorphism $H^1_\dR(E_P) \xrightarrow{\sim} V$ sending the Hodge line to $L_1$. Retaining only reduced directions modulo $\xi$ does not determine this comparison even modulo $\xi^2$.}
  \item \emph{Complete submodule-history transport (all forward and backward iterates, inclusions, quotients, and reductions), together with the determinant arrow, polarization, Hodge line, connection, and central $[-1]$, do not determine the integral Frobenius plane on the weak ordered chart. Explicitly, on $(\Z_5,(5))$ at $t=2$, the elliptic curve $z^2 = w(w-1)(w-2)$ (trace $-2$) and its quadratic twist by $-23$ (corrected diagonally on crystalline eigenlines to preserve the alternating pairing and lifted via Serre--Tate) produce identical submodule histories, Hodge lines, polarizations, and graph boxes in both Hodge-first and image-first conventions, while having traces $-2$ and $+2$.}
  \item \emph{Conversely, for elementary height-one arrows on identified free planes over a local prism with $2$ invertible, equality of determinants and equality of the images of three transverse source lines on the punctured spectrum leave at most a common sign $\pm 1$.}
\end{enumerate}

\medskip
\noindent\textbf{Theorem~E (Linear Frobenius from the Laurent cocycle; \S\ref{sec:laurent-linear}).}
\emph{In characteristic $p \ge 5$, the Laurent de~Rham cocycle $(\alpha_0,\alpha_\infty,h) = (-dw\omega,\,-dt\omega/w,\,z/w)$ (with $\omega = dw/(2z)$) on $E_P$ defines a canonical linear transport}
\[
  \Phi_{\mathrm{lin}} \colon \Frob^*(V/L_1) \longrightarrow V
\]
\emph{whose image is a rank-one subbundle on the entire ordered locus—in particular, $\Phi_{\mathrm{lin}}$ is fibrewise nonzero even at every supersingular point. In the normalized adapted frame, its composition with the projection $V \to V/L_1$ is multiplication by $[w^{p-1}]f^{(p-1)/2}$. At $p=5, t=2$, this scalar is $13 \equiv 3 \pmod 5$ (versus $2 \pmod 5$ for the $-23$-twist), separating opposite arrows before any closing is supplied.}

\medskip
\noindent\textbf{Theorem~F (Crystalline lift and untwisted prismatic lattice; \S\ref{sec:integral-range}).}
\emph{Let $(V,\mathrm{vol},L_1,\dots,L_4)$ be lifted over a $p$-adically complete smooth formal base $\Spf A$ over $\Z_p$ ($p \ge 5$) equipped with a Frobenius lift $\varphi$.}
\begin{enumerate}
  \item \emph{Crystalline evaluation of $E_P$ on the crystalline prism $(A,(p))$ endows $V$ with a functorial filtered polarized $F$-crystal whose reduction modulo $p$ induces the linear map $\Phi_{\mathrm{lin}}$ of Theorem~E.}
  \item \emph{Assume moreover that $\varphi \colon A \to A$ is finite faithfully flat, and write $C = H^1_\crys(E_{P,A/p}/A)$ and $M = H^1_\Delta(E_{P,A/p}/A)$. Then the untwisted prismatic module identifies canonically with the enlarged lattice}
  \[
    M \;\cong\; C + p^{-1} L_1 \;\subset\; C[1/p].
  \]
  \emph{In the adapted volume frame, $V \xrightarrow{\sim} M$ sends $(a,b)$ to $(a/p,b)$, the pairing $p\langle\cdot,\cdot\rangle$ is unimodular on $M$, and the Frobenius matrix is $D^{-1}F_C\varphi(D)$ for $D = \diag(p^{-1},1)$. However, the Gauss--Manin connection on $C$ does not in general preserve $M$: on the moving Legendre chart, differentiating $a/p$ introduces the non-integral second fundamental form term $p^{-1} \cdot \frac{dt}{2t(t-1)}$.}
\end{enumerate}

\subsection{Relationship to prior publications and literature}
\label{subsec:prior-work}

To avoid any ambiguity about priority or overlap, we state explicitly how each part of this manuscript relates to our earlier papers and to the external literature.

\begin{itemize}
  \item \emph{Comparison with \cite{DuchetAnnez2026Obs} (Hexagon \texttt{2612.10479}).} Section~7 of~\cite{DuchetAnnez2026Obs} introduced the ringed position topos $\mathbf Y_I$ on marked supplies $(H,\sigma,L_c)$, proved the finite locally constant equivalence $\FLC(\mathbf Y_I) \simeq \FLC(\mathbf U_I) \simeq \FLC(\mathbf V_I) \simeq \Fin_{\mathrm{cont}}(\Pi^I)$ with closed repetition $\Delta_{ij}$ and commuting partial transports on finite covers, and constructed free and doubled witness charts $a_I, a_I^{(2)}$. That work used the \emph{big \'etale} classifying topos of strictly henselian local rings $H/(y) \to K_y$ with geometric residue law $t_y^{(k)}(a) - a^{p^k} \in pK_y$.

  The present paper credits~\cite{DuchetAnnez2026Obs} for that finite-cover theorem and does not present the equivalence $\Fin_{\mathrm{cont}}(\Pi^I)$ as new in isolation. Instead, \S\ref{sec:small-germ} reformulates the observation geometry on the \emph{small-germ affine \'etale site} of $H/y$ (where the $p$-fibre of a periodic section is clopen and relative Frobenius gives coherent axioms), while \S\S\ref{sec:patching-nerve}--\ref{sec:operator-jets} and all of Part~II (\S\S\ref{sec:signed-curve}--\ref{sec:scope}) are entirely new: simplicial primitive-witness descent $C_\bullet(I)$, flatness of $D/F$, closed scalar repetition $D\otimes_F D$ without restricting supply arrows, two-step Beauville--Laszlo integral patching with Bhatt--Scholze Fontaine quotients, the fixed-fibre collision obstruction, unsplit operator jets $(Q,T,b)$, the signed elliptic scheme $E_P$, the $(\Z_5,(5))$ sign obstruction, the supersingular-safe Laurent linear Frobenius, and the untwisted prismatic lattice $C + p^{-1}L_1$.
  \item \emph{Comparison with \cite{DuchetAnnez2026Nygaard} (Hexagon \texttt{2612.06245v3}).} The paper~\cite{DuchetAnnez2026Nygaard} constructs a \emph{one-leg} global Nygaard-filtered prismatization stack $\mathcal X_N^{\mathcal N}$ over $\Z[1/N]$ by gluing $\mathrm{WCart}_p^{\mathcal N}$ along $[\A^1/\Gm]_{\Z[1/N]}$, computes its finite \'etale covers $\FEt(\mathcal X_N^{\mathcal N}) \simeq \Fin(\Pi_N)$, and establishes unconditional one-leg abelian-scheme $F$-gauges. It does not construct multi-leg Cartier-graph patching over varying supplies, simplicial witness descent, or the signed rank-two ordered-curve crystalline and prismatic lifts studied here.
  \item \emph{Earlier foundational works.} The companion preprints~\cite{DuchetAnnez2026NoGo,DuchetAnnez2026NonComm,DuchetAnnez2026Rigidity} and Part~I of~\cite{DuchetAnnez2026Obs} analyze arithmetic collision geometry, matched bundles on the marked Witt site, finite-cover extension, and structural obstructions to naive global multi-leg shtuka models; the present paper operates strictly within the unobstructed relative and signed ordered regimes delineated by those results.
  \item \emph{External literature.} Our patching arguments build on Beauville--Laszlo gluing~\cite{BeauvilleLaszlo1995,StacksProject} and strict $p$-rings~\cite{SerreLocalFields}; our Fontaine-ring and crystalline/prismatic comparisons rely on Bhatt--Scholze~\cite[Thms.~1.8(1), 3.10, 5.2]{BhattScholze2022}, Berthelot--Ogus~\cite[Ch.~7]{BerthelotOgus1978}, and Ansch\"utz--Le~Bras~\cite{AnschutzLeBras2023}; the coherent-topos point theorem is Deligne's theorem~\cite[Exp.~VI]{SGA4}; and the canonical lift in Theorem~D uses Serre--Tate deformation theory~\cite{Katz1981}.
\end{itemize}

\begin{table}[htbp]
  \centering
  \caption{Scope, base rings, hypotheses, and negative boundaries across the paper.}
  \label{tab:scope}
  \renewcommand{\arraystretch}{1.28}
  \small
  \begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.55cm}>{\raggedright\arraybackslash}p{2.05cm}>{\raggedright\arraybackslash}p{4.30cm}>{\raggedright\arraybackslash}X@{}}
    \toprule
    \textbf{Component} & \textbf{Base ring} & \textbf{Standing hypotheses} & \textbf{What is proved vs.\ excluded} \\
    \midrule
    Witness nerve \& small germs (\S\S 2--3) & $R = \Z[1/23]$ & $\Z$-torsion-free $H$, $\sigma$, primitive regular nonunits $(p,y,\delta_p y)=H$. & Flat $D/F$, normal $C/Y_i$, $\FLC(\mathbf Y_I^{\sm}) \simeq \Fin_{\mathrm{cont}}(\Pi^I)$; \emph{not} all covers of tensor spectra. \\
    2-step patching \& motion (\S 4) & $R = \Z[1/23]$ & Finite prime set $P$, marked product $f_p$; cartesian families on $C_\bullet(I)$. & Effective B--L patching, $B_p = W(\widehat S_{\bar f_p})$, slot pullback; \emph{no} fixed-fibre transport across collision. \\
    Operator jets (\S 5) & Any ring $A$ & Rank-2 bundle $V$, monic $f=\prod(X-z_j)$, finite projective $Q=M/L$. & Exact classification $(Q,T,b)$; ordered factorization iff flag; \emph{no} fpqc-local splitting in general. \\
    Signed curve \& sign obs.\ (\S\S 6--7) & $R[1/6] = \Z[1/138]$ & Oriented plane $(V,\mathrm{vol})$ + 4 ordered pairwise transverse lines. & $E_P = P\times^{\mu_2} E$, $H^1_\dR\cong V$; $(\Z_5,(5))$ sign obstruction (traces $\pm 2$); converse 3-line rigidity. \\
    Laurent map \& crystal (\S 8) & $\F_p$ ($p\ge 5$); smooth $\Spf A/\Z_p$ & Smooth formal lift with $\varphi$ (and finite flat $\varphi$ for $M = C + p^{-1}L_1$). & Subbundle $\Frob^*(V/L_1)\to V$ (ss.-safe); $F$-crystal and $M=C+p^{-1}L_1$; $\nabla(M)\not\subset M$; \emph{no} general perfect-prism PD lift. \\
    \bottomrule
  \end{tabularx}
\end{table}

\subsection{Notation and observation conventions}

Throughout Part~I, $R = \Z[1/23]$, and a \emph{retained prime} means a rational prime $p \ne 23$. We work inside a fixed Grothendieck universe. For any $R$-algebra $H$ with an endomorphism $\sigma$ lifting Frobenius modulo every retained prime $p$, the $p$-derivation $\delta_p \colon H \to H$ is uniquely determined when $H$ is $\Z$-torsion-free by $p\delta_p(h) = \sigma(h) - h^p$.

We emphasize four standing conventions that prevent subtle misreadings:
\begin{enumerate}
  \item \emph{Positions are sections, not ideals.} A marked position is an actual regular nonunit $y_i \in H$ (though the graph equation $X - y_i$ or cut equation $y_i$ may be replaced by an associate when forming modifications). Horizontal sections alone need not select a single prime: the prime $p$ is read from the positive residue characteristic of an observed geometric germ on $H/y_i$.
  \item \emph{Small-germ vs.\ big-\'etale observation.} In \S\ref{sec:small-germ}, each mark $y$ is observed via the affine small \'etale site of $H/y$ with coherent point axioms and relative-Frobenius transport on the clopen $p$-fibre of periodic returns, retaining all target extensions $c \to d$ even on open subtopoi. This differs from the big strictly henselian site of~\cite[§7]{DuchetAnnez2026Obs} while producing the same finite local systems $\Fin_{\mathrm{cont}}(\Pi^I)$.
  \item \emph{Family pullback vs.\ fixed-fibre transport.} Independent slot advances $\sigma_i$ act on the cosimplicial presentation $C_\bullet(I)$ and hence by pullback on cartesian families over varying tuples; they do not act as automorphisms of an arbitrary fixed ambient ring $H$, nor do they descend natively through multiplication to a single shared test ring.
  \item \emph{Hodge-first vs.\ image-first conventions.} In Part~II, the signed elliptic curve $E_P$ sends the Hodge line $H^0(E_P,\Omega^1)$ to the first direction $L_1$ (\emph{Hodge-first}). When a modification history orders the Frobenius image line first (\emph{image-first}), the two conventions do not share the identity comparison whenever Hodge kernel and Frobenius image are distinct (\S\ref{subsec:hodge-vs-image}).
\end{enumerate}

% ============================================================================
\partbanner{Part I}{Relative Arithmetic Positions,\\ Witness Descent, and Operator Jets}{Relative Arithmetic Positions, Witness Descent, and Operator Jets}{Simplicial primitive witnesses, coherent small-germ covers, two-step Beauville--Laszlo integral patching, the fixed-fibre collision obstruction, and unsplit polynomial operator jets.}
% ============================================================================

% ============================================================================
\section{Free $\delta$-Algebras, Primitive Witnesses, and Flatness}
\label{sec:witnesses}
% ============================================================================

\secguide{We construct the free $\delta$-algebra $F$ and the primitive witness algebra $D$ over $R=\Z[1/23]$, prove flatness of $D/F$, establish normality of marked quotients $C/Y_i$, and eliminate inertia at every retained prime via perfectoid radical towers (including both $\pi = 2$ and $\pi = -2$ at $p=2$).}

\subsection{Supplies, free $\delta$-algebras, and primitive witnesses}

\begin{definition}[Test algebras and marked supplies]
\label{def:supply}
A \emph{test algebra} over $R = \Z[1/23]$ is a nonzero $\Z$-torsion-free $R$-algebra $H$ equipped with a ring automorphism $\sigma \colon H \xrightarrow{\sim} H$ such that $\sigma(h) \equiv h^p \pmod{pH}$ for every retained prime $p \ne 23$ and every $h \in H$. A \emph{primitive regular nonunit} in $H$ is a noninvertible nonzerodivisor $y \in H$ satisfying
\begin{equation}
  \label{eq:primitive}
  (p, y, \delta_p y) = H \qquad \text{for every retained prime } p \ne 23.
\end{equation}
A \emph{supply} is a test algebra $(H,\sigma)$ together with a finite list $L$ of bilateral $\sigma$-orbits of primitive regular nonunits. A morphism of supplies is a $\sigma$-equivariant $R$-algebra homomorphism carrying listed elements to listed elements. For a finite nonempty index set $I$, an \emph{$I$-marked supply} selects a tuple $(y_i)_{i\in I}$ of listed elements, and morphisms preserve the selected tuple.
\end{definition}

Condition~\eqref{eq:primitive} is functorial under arbitrary $\sigma$-equivariant algebra maps. Notice that no condition on translated coincidences of extra supply elements is imposed.

To present the functor of primitive sections, start inside the rational polynomial ring $\Q[Y_j : j \in \Z]$ equipped with the index shift $\sigma(Y_j) = Y_{j+1}$. Let $F \subset \Q[Y_j : j \in \Z]$ be the smallest $R$-subalgebra containing $Y = Y_0$ that is stable under $\sigma^{\pm 1}$ and under all $p$-derivations $\delta_p$ for retained primes $p \ne 23$. By rational evaluation and $\Z$-torsion-freeness, $F$ is the free test algebra on one generator $Y$: for any test algebra $(H,\sigma)$ and any $y \in H$, there is a unique $\sigma$-equivariant $R$-algebra map $F \to H$ sending $Y \mapsto y$. Thus condition~\eqref{eq:primitive} means precisely that $\Spec H \to \Spec F$ factors through the open union $D(p) \cup D(Y) \cup D(\delta_p Y)$ for every retained prime $p \ne 23$. (We treat the intersection of these opens purely as a subfunctor of $\Spec F$, without assuming it is open or representable by a scheme.)

Now enlarge the rational polynomial ring by adjoining independent bilateral orbits of variables $a_{p,j}, b_{p,j}$ ($j \in \Z$) for every retained prime $p \ne 23$. Inside this larger rational polynomial ring, define the elements
\begin{equation}
  \label{eq:witness-eq}
  c_p \;=\; \frac{a_p Y + b_p \delta_p Y - 1}{p} \qquad (p \ne 23),
\end{equation}
where $a_p = a_{p,0}$ and $b_p = b_{p,0}$, and let $D$ be the smallest $R$-subalgebra containing $F$, all $a_{p,j}, b_{p,j}$, and all $c_p$ that is stable under $\sigma^{\pm 1}$ and under all $\delta_q$ ($q \ne 23$). More generally, for any integer $r \ge 1$, let $D^{(r)}$ be constructed identically using $r$ independent witness families $(a_{p,j}^{(\alpha)}, b_{p,j}^{(\alpha)}, c_p^{(\alpha)})$ ($1 \le \alpha \le r$) per retained prime $p$ over the same $Y$.

Every primitive section $y \in H$ lifts to a $\sigma$-equivariant homomorphism $D \to H$: for each retained prime $p$, equation~\eqref{eq:primitive} yields elements $\bar a_p, \bar b_p \in H/pH$ with $\bar a_p \bar y + \bar b_p \overline{\delta_p y} = 1$; lifting $\bar a_p, \bar b_p$ arbitrarily to $a_p, b_p \in H$ makes $a_p y + b_p \delta_p y - 1$ divisible by $p$, and since $H$ is $\Z$-torsion-free and closed under $\sigma^{\pm 1}$ and all $\delta_q$, rational evaluation restricts uniquely to a $\sigma$-equivariant map $D \to H$.

\subsection{Flatness, normality, and arithmetic covers of witness quotients}

\begin{theorem}[Flatness, normality, and inertia vanishing]
\label{thm:witness-flat-normal}
Let $I$ be a finite nonempty set and let $(r_i)_{i\in I}$ be positive integers. Form the $R$-tensor product
\[
  C \;=\; \bigotimes_{i\in I,\, R} D^{(r_i)}
\]
with total shift $\sigma = \bigotimes_i \sigma_i$ and marked elements $Y_i$ ($i\in I$). Then:
\begin{enumerate}
  \item $D$ is flat over $F$, and the natural map $D^{\otimes_F r} \to D^{(r)}$ is an isomorphism for every $r \ge 1$.
  \item $C$ is a flat domain over $R$, each $Y_i$ is a primitive regular nonunit in $C$, and $B_i = C/Y_i$ is a normal flat $R$-domain.
  \item Pullback along $R \to B_i$ induces an equivalence of categories of finite \'etale covers $\FEt(R) \xrightarrow{\sim} \FEt(B_i)$.
\end{enumerate}
\end{theorem}

\begin{proof}
We establish the three claims in four steps: mod-$p$ perfection, flatness over $F$, integral normality of $B_i = C/Y_i$, and inertia vanishing via perfectoid radical towers.

\medskip
\noindent\emph{Step 1: Perfect mod-$p$ reductions.}
For any test algebra $B$ and retained prime $p$, the automorphism $\sigma$ reduces to Frobenius on $B/p$, so $B/p$ is a perfect $\F_p$-algebra. By the strict $p$-ring theorem~\cite[Ch.~II, \S 5]{SerreLocalFields}, $\widehat B_p = W(B/p)$, and for any perfect $\F_p$-algebra $S$, $\sigma$-equivariant maps $B \to W(S)$ correspond bijectively to $\F_p$-algebra maps $B/p \to S$ by uniqueness of strict lifts.

Write $x = \bar Y \in F/p$ and $e = \overline{\delta_p Y} \in F/p$. Expanding $Y = [x] + p[v] + \cdots$ in $W(F/p)$, we compute
\[
  \sigma(Y) - Y^p \;=\; ([x^p] + p[v^p] + \cdots) - ([x^p] + p\cdot p\cdots) \;\equiv\; p[v^p] \pmod{p^2},
\]
so $e = v^p$ is the $p$-th power of the second Witt coordinate (note that the cross-terms in $([x]+p[v])^p$ are divisible by $p^2$ even when $p=2$, because $2[x]\cdot 2[v] = 4[xv] \equiv 0 \pmod 4$). By representability on perfect $\F_p$-algebras $S$:
\begin{itemize}
  \item $F/p$ is the perfected polynomial $\F_p$-algebra on all Witt coordinates of $Y$;
  \item in $D/p$, the only integrality condition imposed at $p$ is that $a_p Y + b_p \delta_p Y - 1 \in pW(S)$, i.e.\ $\bar a_{p,0} x + \bar b_{p,0} e = 1$, because all other defining denominators $q \ne p$ are units in $W(S)$ and the higher Witt coordinates of $a_p, b_p$ as well as all variables indexed by $q \ne p$ remain free perfected polynomial variables.
\end{itemize}
Hence $D/p$ is obtained from $F/p$ by adjoining perfected free variables and imposing the single linear equation $\bar a_{p,0} x + \bar b_{p,0} e = 1$ (and similarly $r$ independent such equations for $D^{(r)}/p$).

\medskip
\noindent\emph{Step 2: Flatness of $D/F$ and identification of $D^{\otimes_F r}$.}
On the open cover $\{D(x), D(e)\}$ of $\Spec(D/p)$, one solves for $\bar a_{p,0}$ on $D(x)$ and for $\bar b_{p,0}$ on $D(e)$; on each chart $D/p$ becomes a perfected polynomial algebra over $(F/p)[x^{-1}]$ or $(F/p)[e^{-1}]$, hence flat over $F/p$. Thus $D/p$ is flat over $F/p$ for every retained prime $p$. Rationally, $D \otimes_\Z \Q$ is a polynomial ring over $F \otimes_\Z \Q$, hence flat over $F \otimes_\Z \Q$.

To deduce flatness of $D$ over $F$, observe that for any $F/p$-module $N$, since $p$ is a nonzerodivisor on both $F$ and $D$, we have $N \otimes_F^{\mathbf L} D \simeq N \otimes_{F/p}^{\mathbf L} (D/p) \simeq N \otimes_{F/p} (D/p)$, so $\Tor_k^F(N,D) = 0$ for all $k > 0$. By d\'evissage and filtered colimits, $\Tor_k^F(N,D) = 0$ ($k > 0$) for every $\Z$-torsion $F$-module $N$. For a $\Z$-torsion-free $F$-module $M$, the short exact sequence $0 \to M \to M \otimes_\Z \Q \to T \to 0$ has $\Z$-torsion cokernel $T$, and the long exact $\Tor$-sequence yields $\Tor_1^F(M,D) = 0$ (since $\Tor_1^F(M_\Q,D) = 0$ and $\Tor_2^F(T,D) = 0$). Finally, for an arbitrary $F$-module $N$, splitting off its $\Z$-torsion submodule shows $\Tor_1^F(N,D) = 0$. Therefore $D$ is flat over $F$.

By flatness of $D/F$, the iterated tensor product $D^{\otimes_F r}$ is $\Z$-torsion-free and injects into its rationalization $(D_\Q)^{\otimes_{F_\Q} r}$, where it coincides with the subalgebra $D^{(r)}$ generated by $r$ independent witness families. This proves~(1).

\medskip
\noindent\emph{Step 3: Domain property and normality of $B_i = C/Y_i$.}
Since each $D^{(r_i)}$ is $R$-flat and rationally a polynomial ring over $\Q$, $C$ is $R$-flat and injects into its rational polynomial ring $C_\Q$, so $C$ is a domain. For each retained prime $p$, $C/p = \bigotimes_{i,\F_p} (D^{(r_i)}/p)$ is reduced and integral: in each factor $D^{(r_i)}/p$, the open charts $D(x_i)$ and $D(e_i)$ are perfected polynomial domains with nonempty dense intersection. Since $x_i = \bar Y_i$ is nonzero on the integral domain $C/p$, $Y_i$ is regular modulo $p$ for every retained prime $p$. Hence $B_i = C/Y_i$ is $\Z$-torsion-free, and since $B_i \otimes_\Z \Q = C_\Q/(Y_i)$ is a polynomial ring over $\Q$, $B_i$ is a flat $R$-domain.

Fix $i \in I$ and write $B = C/Y_i$, $x = \bar Y_i$, $e = \overline{\delta_p Y_i} \in C/p$. Because $a_{p,0} x + b_{p,0} e = 1$ in $C/p$, the element $e$ becomes a unit on the reduced divisor $x=0$, and $(C/p)/(x)$ is an integral domain (being a tensor product of perfected polynomial rings over $\F_p$ on the remaining coordinates, with $e$ inverted and $b_{p,0} = e^{-1}$). In $C/p$, every nonzero element factors uniquely as $x^r v$ with $r \in \Z[1/p]_{\ge 0}$ and $v \in C/p$ nonzero modulo $x$: on $D(e)$ this is ordinary polynomial valuation at a finite $p$-power root stage, and on $D(x)$ the element $x$ is already a unit, so division extends globally.

Passing to the $p$-adic completion $\widehat B_p$, regularity of $Y_i$ modulo $p$ and successive lifting show that completion commutes with quotienting by $Y_i$:
\[
  \widehat B_p \;=\; W(C/p)/(Y_i).
\]
In $W(C/p)$, the relation $Y_i = [x] + p\eta_0$ holds modulo $p^2$ with $\eta_0$ reducing to $v_0$ ($v_0^p = e$). Since $e$ is a unit modulo $x$ and $p$ lies in the Jacobson radical of $W(C/p)/(Y_i)$, we obtain $[x] = p\eta$ in $\widehat B_p$ for a unit $\eta \in \widehat B_p^\times$. Consequently, every nonzero element $u \in \widehat B_p$ admits an expansion $u = p^n [x^r] v$ with $n \in \Z_{\ge 0}$, $r \in \Z[1/p] \cap [0,1)$, and $v \in \widehat B_p$ whose reduction modulo $(p,x)$ is nonzero: indeed, after factoring out the maximal power of $p$ and reducing modulo $p$ to obtain leading term $[x^r]v_0$ ($0 \le r < 1$), any higher $p$-adic error can be rewritten using $p = [x^r][x^{1-r}]\eta^{-1}$ to factor out $[x^r]$. The total valuation $n + r \in \Z[1/p]_{\ge 0}$ is additive because $(C/p)/(x)$ is a domain.

Therefore, inverting $p$ in $\widehat B_p$ produces no integral elements of negative $(n+r)$-valuation. Now let $\alpha \in \mathrm{Frac}(B)$ be integral over $B$. Then $\alpha$ is integral over the polynomial ring $B_\Q$, which is normal, so $\alpha \in B_\Q$. Clearing integer denominators writes $\alpha = b/N$ with $b \in B$ and $N \in \Z_{\ge 1}$ coprime to $23$. For every prime power $p^k \parallel N$, integrality of $b/p^k$ over $\widehat B_p$ forces its $(n+r)$-valuation to be nonnegative, whence $b \in p^k \widehat B_p \cap B = p^k B$. Thus $\alpha \in B$, proving that $B_i = C/Y_i$ is normal.

\medskip
\noindent\emph{Step 4: Finite \'etale covers and perfectoid radical inertia tests.}
By finite presentation and complex comparison for affine space, every finite \'etale cover of the rational polynomial ring $B_\Q$ descends uniquely to $\Q$. Because $B$ is a normal domain with $B \subset B_\Q$, restriction $\FEt(B) \to \FEt(B_\Q)$ is fully faithful: any generic section of the finite \'etale Hom-scheme between two covers extends across $B$ by normality.

It remains to show that every finite \'etale cover $X \to \Spec B$ is unramified over every retained prime $p \ne 23$ when descended to $\Q$. Let $K = \Q_p^\nr$ be the maximal unramified extension of $\Q_p$, and form the radical tower
\[
  K_\pi \;=\; \bigcup_{n \ge 0} K(\pi^{1/p^n}),
\]
taking $\pi = p$ for every retained prime $p$, and taking \emph{both} $\pi = 2$ and $\pi = -2$ when $p=2$. Let $\widehat K_\pi$ be its $p$-adic completion with valuation ring $\OO_{\widehat K_\pi}$. By Eisenstein bases at each stage, the Frobenius endomorphism on $\OO_{\widehat K_\pi}/p$ is surjective (each uniformizer $\pi^{1/p^n}$ is a $p$-th power of $\pi^{1/p^{n+1}}$) and the valuation is nondiscrete; hence $\widehat K_\pi$ is a perfectoid field~\cite{BhattScholze2022}.

Inside $W(\OO_{\widehat K_\pi}^\flat)$, choose a compatible system $\pi^\flat = (\pi, \pi^{1/p}, \pi^{1/p^2}, \dots) \in \OO_{\widehat K_\pi}^\flat$ and set $Y_i = [\pi^\flat] - \pi$, while setting $Y_j = 1$ for $j \ne i$. At the zero locus of the first Witt coordinate $\pi^\flat$, the first Witt correction of $[\pi^\flat] - \pi$ is $-\pi/p$, which is a unit in $W(\OO_{\widehat K_\pi}^\flat)$ (namely $-1$ for $\pi=p$, and $+1$ for $\pi=-2$). Choosing witnesses for these primitive sections and composing with Fontaine's surjection $\theta \colon W(\OO_{\widehat K_\pi}^\flat) \twoheadrightarrow \OO_{\widehat K_\pi}$ (which kills $[\pi^\flat] - \pi$) yields an $R$-algebra map $B = C/Y_i \to \OO_{\widehat K_\pi}$. Because $\OO_{\widehat K_\pi}$ is a complete valuation ring with algebraically closed residue field $\overline{\F}_p$, the finite \'etale cover $X \times_B \OO_{\widehat K_\pi}$ splits completely. Hence the inertia subgroup of $\mathrm{Gal}(\overline{\Q}_p/K)$ fixing $K_\pi$ fixes $\widehat K_\pi$ and acts trivially on the geometric fibre of $X$.

Now let $L/K$ be the finite Galois extension cut out by the inertia action on $X$. It must lie inside $K_\pi$ for every allowed choice of $\pi$. Since $K_\pi/K$ is a union of extensions of $p$-power degree, $[L:K]$ is a power of $p$. If $L \ne K$, then $L/K$ contains a cyclic Galois subextension $L_0/K$ of degree $p$. Let $n \ge 1$ be minimal such that $L_0 \subset K(\pi^{1/p^n})$.
\begin{itemize}
  \item If $p$ is odd, $K(\pi^{1/p^n})/K(\pi^{1/p^{n-1}})$ has degree $p$, so $L_0 K(\pi^{1/p^{n-1}}) = K(\pi^{1/p^n})$ would be Galois over $K(\pi^{1/p^{n-1}})$, forcing $\zeta_p \in K(\pi^{1/p^n})$. This is impossible because $[K(\zeta_p):K] = p-1$ by Eisenstein's criterion, coprime to $p^n$.
  \item If $p=2$, let $L_0 = K(\sqrt b)$ with $b \in K^\times$. If $n \ge 2$, then $\sqrt b \in K(\pi^{1/2^n}) \setminus K(\pi^{1/2^{n-1}})$, so $b$ becomes a square after adjoining the square root of the uniformizer $\pi^{1/2^{n-1}}$; thus $b / \pi^{1/2^{n-1}}$ would be a square in $K(\pi^{1/2^{n-1}})$, impossible because $b \in K^\times$ has even valuation in $K(\pi^{1/2^{n-1}})$ whereas $\pi^{1/2^{n-1}}$ has valuation $1$. Hence $n=1$ and $L_0 = K(\sqrt{\pi})$. Comparing $\pi = 2$ and $\pi = -2$, we have $K(\sqrt 2) \ne K(\sqrt{-2})$ because $-1$ is not a square in $K = \Q_2^\nr$ (its Eisenstein polynomial $(T+1)^2 + 1 = T^2 + 2T + 2$ is irreducible over $K$).
\end{itemize}
In every case, $L = K$. Thus the descended finite \'etale $\Q$-scheme is unramified at every retained prime $p \ne 23$, so it extends uniquely to a finite \'etale $R$-scheme. Full faithfulness identifies its pullback to $B$ with $X$, proving~(3).
\end{proof}

% ============================================================================
\section{Small-Germ Observation Topoi and Finite Arithmetic Covers}
\label{sec:small-germ}
% ============================================================================

\secguide{We formulate the coherent small-germ observation topos $\mathbf Y_I^{\sm}$ on marked supplies, distinguish its observation convention from the big-\'etale site of~\cite[\S 7]{DuchetAnnez2026Obs}, and prove directly via point-separation K\"unneth and witness charts that $\FLC(\mathbf Y_I^{\sm}) \simeq \Fin_{\mathrm{cont}}(\Pi^I)$ globally and on both distinct-section and disjoint-orbit opens.}

\subsection{The coherent small-germ site and clopen $p$-fibres at returns}

Let $(H,\sigma,L)$ be a supply over $R = \Z[1/23]$. For each listed section $y \in L$, we observe the \emph{affine small \'etale site} of $H/y$ with finite covering families, together with invertible identifications of point functors along $\sigma \colon H/y \xrightarrow{\sim} H/\sigma y$.

When a listed section is periodic—i.e.\ $\sigma^k y = y$ for some $k > 0$—we impose an arithmetic compatibility axiom on positive-characteristic fibres. The geometric justification is immediate:

\begin{lemma}[Clopen $p$-fibre of a periodic section]
\label{lem:clopen-return}
Let $(H,\sigma)$ be a test algebra and $y \in H$ a primitive regular nonunit satisfying $\sigma^k y = y$ for some integer $k > 0$. For every retained prime $p$, the closed locus $V(p) \subset \Spec(H/y)$ is clopen.
\end{lemma}

\begin{proof}
Because $\sigma$ reduces to the $p$-th power map modulo $p$, the identity $\sigma^k y = y$ implies $y^{p^k} \equiv y \pmod{pH}$, i.e.
\[
  y(1 - y^{p^k-1}) \;\in\; pH.
\]
Let $\mathfrak q \subset H$ be any prime ideal containing $(p,y)$. In the localization $H_{\mathfrak q}$, the element $1 - y^{p^k-1}$ is a unit, so $y = p b$ for some $b \in H_{\mathfrak q}$. Applying $\delta_p$ to $y = pb$ gives
\[
  p \delta_p y \;=\; \sigma(p b) - (pb)^p \;=\; p(\sigma(b) - p^{p-1} b^p),
\]
whence $\delta_p y = \sigma(b) - p^{p-1} b^p \equiv b^p \pmod{p H_{\mathfrak q}}$. Since $(p,y,\delta_p y) = H$, the element $\delta_p y$ is a unit in $H_{\mathfrak q}$, forcing $b \in H_{\mathfrak q}^\times$. Thus $p = b^{-1} y = 0$ in $(H/y)_{\mathfrak q}$. Because this holds at every prime $\mathfrak q$ of $H/y$ above $p$, the annihilator of $p$ in $H/y$ is not contained in any prime of $V(p)$, so $p$ vanishes on a Zariski open neighborhood of $V(p)$ in $\Spec(H/y)$. Therefore $V(p)$ is both open and closed in $\Spec(H/y)$.
\end{proof}

\begin{definition}[Small-germ observation topos of a supply]
\label{def:small-germ-topos}
For a supply $c = (H,\sigma,L)$, define the \emph{small-germ observation topos} $\mathcal T(c)$ to be the classifying topos of finite-limit-preserving point functors on the disjoint union of affine small \'etale sites of $H/y$ ($y \in L$) that send finite \'etale covering families to jointly surjective families, equipped with invertible transport identifications along $\sigma \colon H/y \xrightarrow{\sim} H/\sigma y$, subject to the following coherent return axiom: whenever $\sigma^k y = y$ ($k > 0$), on the clopen $p$-fibre $V(p) \subset \Spec(H/y)$ of Lemma~\ref{lem:clopen-return}, the $k$-fold return transport coincides on every \'etale sort with the canonical relative-Frobenius transport (raising sections to the $p^k$-th power). No axiom is imposed on horizontal (characteristic-zero) returns.
\end{definition}

Let us verify the exact relationship between this coherent axiom and strict arithmetic lifts. For any geometric point $s$ of $\mathcal T(c)$ at a periodic section $y$ over characteristic $p$, lifting separable polynomials locally detects every element of the separable closure of the residue field; thus the coherent relative-Frobenius axiom forces the return automorphism on separable residue closures to be the $p^k$-th power map. Conversely, if one lifts $s$ to the ambient strict localization of $H$ at the prime above $p$, pointed \'etale lifting supplies a unique shift over $\sigma$ inducing Frobenius on the residue closure, and its $k$-fold iterate forces this exact residue law. By Deligne's theorem~\cite[Exp.~VI]{SGA4}, coherent topoi have enough points.

A morphism of supplies $f \colon c \to d$ induces a geometric morphism $\mathcal T(d) \to \mathcal T(c)$ by contracting germs: precomposing point functors with base change of \'etale neighborhoods preserves every original return and therefore preserves the coherent return axioms. Thickened sites $H/y^n$ define the same topos by topological invariance of the small \'etale site, while retaining their own structure rings; strict local rings map by contraction without any claim of isomorphism.

\begin{remark}[Comparison with the big-\'etale site of~\cite{DuchetAnnez2026Obs}]
\label{rem:small-vs-big}
In~\cite[\S 7]{DuchetAnnez2026Obs}, the observation topos was built from the big \'etale site of strictly henselian localizations $H/(y) \to K_y$ with the geometric return law $t_y^{(k)}(a) - a^{p^k} \in pK_y$. Definition~\ref{def:small-germ-topos} works directly with the coherent small \'etale site of $H/y$ without introducing ambient strictly henselian probe rings in the site itself, using Lemma~\ref{lem:clopen-return} to express the return law purely as a coherent equality on clopen $p$-fibres. As Theorem~\ref{thm:small-germ-flc} shows below, both conventions yield the same finite locally constant category $\Fin_{\mathrm{cont}}(\Pi^I)$, while the small-germ formulation interfaces directly with the witness nerve $C_\bullet(I)$ in \S\ref{sec:patching-nerve}.
\end{remark}

\subsection{The diagram topos $\mathbf Y_I^{\sm}$ and its opens}

Fix a finite nonempty set $I$. Let $\mathcal S_I$ be the category of $I$-marked supplies (in our fixed universe). Define the \emph{small-germ position topos} $\mathbf Y_I^{\sm}$ as the diagram topos whose objects assign to each arrow $u \colon c \to d$ in $\mathcal S_I$ (a \emph{row}, thinking of $c$ as the selected source supply and $d$ as a target extension) a sheaf $\cF_u \in \mathcal T(d)$, together with:
\begin{itemize}
  \item covariant transition maps $g^* \cF_u \to \cF_{gu}$ for every target extension $g \colon d \to d'$;
  \item contravariant transition maps $\cF_u \to \cF_{uh}$ for every precomposition $h \colon c' \to c$ of the selected source,
\end{itemize}
satisfying the standard functoriality and square-commutativity compatibilities. Finite limits and all colimits are computed entrywise. The structure ring assigns to $u \colon c \to d$ the constant ring $H_d$ with the actual extension homomorphisms.

Inside $\mathbf Y_I^{\sm}$, failure of source equality $y_i = y_j$ (for two distinct indices $i,j \in I$) defines an open subterminal $\mathbf U_{ij}^{\sm}$: precomposition $h \colon c' \to c$ preserves $y_i \ne y_j$ because supply maps carry selected sections to selected sections, and target extensions $g \colon d \to d'$ leave the source $c$ unchanged. Similarly, the open of distinct source sections $\mathbf U_I^{\sm} = \bigcap_{i\ne j} \mathbf U_{ij}^{\sm}$ and the open of disjoint source orbits $\mathbf V_I^{\sm}$ (where $\sigma^n y_i \ne y_j$ for all $n \in \Z$, $i \ne j$) are open subterminals, always retaining all target extensions $c \to d$.

Because no morphism leaves an open subterminal, sheaves terminal on $\mathbf U_{ij}^{\sm}$ are precisely extensions by terminal entries of diagrams supported on the closed complement $\Delta_{ij}^{\sm}$ where $y_i = y_j$ in the source $c$. Deleting the duplicate index identifies $\Delta_{ij}^{\sm}$ canonically with $\mathbf Y_{I/\{i=j\}}^{\sm}$.

\subsection{Point-separation K\"unneth and finite arithmetic covers}

\begin{lemma}[K\"unneth for finite locally constant sheaves on coherent products]
\label{lem:point-sep-kunneth}
Let $\mathcal E_1, \dots, \mathcal E_m$ be connected coherent topoi with finite-cover affine sites whose categories of finite locally constant objects are equivalent to $\Fin_{\mathrm{cont}}(\Pi_1), \dots, \Fin_{\mathrm{cont}}(\Pi_m)$ for profinite groups $\Pi_k$. Then the product topos $\mathcal E = \mathcal E_1 \times \dots \times \mathcal E_m$ is connected and satisfies
\[
  \FLC(\mathcal E) \;\simeq\; \Fin_{\mathrm{cont}}(\Pi_1 \times \dots \times \Pi_m).
\]
\end{lemma}

\begin{proof}
By induction it suffices to treat $m=2$. Present $\mathcal E_1 \times \mathcal E_2$ by product rectangles $U_1 \times U_2$ with covering families generated separately in each factor. Let $\cF \in \FLC(\mathcal E_1 \times \mathcal E_2)$. Because covers are finite, $\cF$ trivializes on a finite grid $\{U_\alpha \times V_\beta\}$ (common refinements in each coordinate refine any finite covering tree). On each overlap rectangle $(U_\alpha \cap U_{\alpha'}) \times (V_\beta \cap V_{\beta'})$, the transition automorphism between constant finite sets is locally constant, hence constant on a finite refinement by rectangles $W_1 \times W_2$.

We claim that any locally constant function $\psi \colon W_1 \times W_2 \to S$ to a finite set $S$ factors through finite clopen partitions of $W_1$ and $W_2$. For each geometric point $q$ of $W_2$, the slice $\psi(-,q)$ is a locally constant $S$-valued function on $W_1$. Since $\psi$ is constant on each rectangle of a finite open cover of $W_1 \times W_2$, each slice $\psi(-,q)$ is determined by the finite set of cover rectangles whose second factor contains $q$; hence only finitely many distinct functions $\psi(-,q)$ occur as $q$ varies. Choose finitely many geometric points $p_1,\dots,p_N$ of $W_1$ separating these finitely many slices. The joint evaluation $q \mapsto (\psi(p_1,q),\dots,\psi(p_N,q))$ partitions $W_2$ into finitely many clopens on which $\psi(-,q)$ is independent of $q$; on each clopen piece, $\psi$ depends only on $W_1$ and partitions $W_1$ into finitely many clopens. Because coherent topoi have enough points, equality on geometric pairs implies equality of sections, proving the claim.

Applying this to the overlap transitions of $\cF$ shows that on each member $V_\beta$ of a finite clopen-refined cover of $\mathcal E_2$, the gluing cocycle in the first variable is independent of the second variable, so $\cF$ is a locally constant family over $\mathcal E_2$ of objects of $\FLC(\mathcal E_1)$. Applying the same argument to the finite Hom-sheaf on overlaps $V_\beta \cap V_{\beta'}$ produces locally constant isomorphisms between these $\FLC(\mathcal E_1)$-objects. Since $\mathcal E_2$ is connected, all fibres have a single isomorphism type $\cF_0 \in \FLC(\mathcal E_1)$ with finite automorphism group $\Aut(\cF_0)$, and descent over $\mathcal E_2$ classifies $\cF$ by a continuous homomorphism $\Pi_2 \to \Aut_{\Pi_1}(\cF_0)$, i.e.\ a continuous action of $\Pi_1 \times \Pi_2$. Morphisms correspond identically to simultaneous $(\Pi_1 \times \Pi_2)$-equivariant maps, and taking rank-one constant sheaves verifies connectedness.
\end{proof}

\begin{theorem}[Finite local systems on $\mathbf Y_I^{\sm}$]
\label{thm:small-germ-flc}
Pullback along the $I$-labelled projections to $\Spec R$ induces equivalences of categories
\[
  \Fin_{\mathrm{cont}}(\Pi^I) \;\xrightarrow{\;\sim\;}\; \FLC(\mathbf Y_I^{\sm}) \;\xrightarrow{\;\sim\;}\; \FLC(\mathbf U_I^{\sm}) \;\xrightarrow{\;\sim\;}\; \FLC(\mathbf V_I^{\sm}).
\]
Moreover:
\begin{enumerate}
  \item Restriction along the closed repetition locus $\Delta_{ij}^{\sm} \subset \mathbf Y_I^{\sm}$ corresponds to diagonal restriction along $\Pi^{I/\{i=j\}} \to \Pi^I$.
  \item The commuting shift identifications transport finite covers on each slot separately, multiply to total shift, fix all spectator projections, and at a length-$k$ return over $p$ act on the moving separable residue closure by the $p^k$-th power map.
  \item The covers realized here are nonabelian and independent across slots (for instance via the splitting field of $X^3 - X - 1$ over $R = \Z[1/23]$).
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\cF$ be a finite locally constant object on $\mathbf Y_I^{\sm}$ (or on $\mathbf U_I^{\sm}$ or $\mathbf V_I^{\sm}$). Every transition map of $\cF$ is invertible: on a trivializing cover it is the identity in constant coordinates, and inverse images of covers remain covers. Consequently, $\cF$ is completely determined (together with its morphisms) by its values $\cF_{\id_c} \in \mathcal T(c)$ at identity rows $\id_c \colon c \to c$ equipped with coherent invertible comparisons along source arrows $h \colon c' \to c$, because any row $u \colon c \to d$ compares $\cF_{\id_c}$ and $\cF_{\id_d}$ through $\cF_u$. Conversely, given a fixed finite rank and coherent invertible source comparisons, pulling back from the source at every row defines an object whose sheaf of bijections from the constant finite set covers entrywise, hence is locally constant.

Now consider the free witness supply $c_0 = (C^{(1)}, \sigma, \{Y_i\}_{i\in I})$ of Theorem~\ref{thm:witness-flat-normal} (with $r_i = 1$ for all $i \in I$, listing only the bilateral orbits of $Y_i$), and the doubled witness supply $c_0^{(2)}$ (with $r_i = 2$ for all $i \in I$). Both $c_0$ and $c_0^{(2)}$ lie in $\mathbf V_I^{\sm} \subset \mathbf U_I^{\sm} \subset \mathbf Y_I^{\sm}$ because the $Y_i$ lie in distinct free orbits. On a supply with free disjoint listed orbits, one representative per orbit determines the entire observation topos freely under $\sigma$-transport, so $\mathcal T(c_0)$ is the product over $i \in I$ of the affine small \'etale topoi of $C^{(1)}/Y_i$, and similarly for $c_0^{(2)}$. By Theorem~\ref{thm:witness-flat-normal}(3), each factor has finite locally constant category $\Fin_{\mathrm{cont}}(\Pi)$ and is connected. Applying Lemma~\ref{lem:point-sep-kunneth} gives
\[
  \FLC(\mathcal T(c_0)) \;\simeq\; \Fin_{\mathrm{cont}}(\Pi^I), \qquad
  \FLC(\mathcal T(c_0^{(2)})) \;\simeq\; \Fin_{\mathrm{cont}}(\Pi^I),
\]
with both topoi connected.

To construct the functor $\Phi \colon \Fin_{\mathrm{cont}}(\Pi^I) \to \FLC(\mathbf Y_I^{\sm})$, let $S$ be a finite continuous $\Pi^I$-set, and choose a finite quotient $G$ of $\Pi$ through which the action factors as $G^I \to \Aut(S)$. Evaluating the regular $G$-torsor over $\Spec R$ on each slot germ $i \in I$ produces a $G^I$-torsor $P_G$ on $\mathbf Y_I^{\sm}$; form the contracted product $\Phi(S) = P_G \times^{G^I} S$. Enlarging $G$ yields canonically the same sheaf by transitivity of contracted products, functorially in $S$.

By construction, restricting $\Phi$ to the free source $c_0$ recovers the equivalence $\Fin_{\mathrm{cont}}(\Pi^I) \xrightarrow{\sim} \FLC(\mathcal T(c_0))$. For any $\cF \in \FLC(\mathbf Y_I^{\sm})$ (or on $\mathbf U_I^{\sm}$ or $\mathbf V_I^{\sm}$), let $S \in \Fin_{\mathrm{cont}}(\Pi^I)$ correspond to $\cF_{\id_{c_0}}$, with canonical isomorphism $\alpha_0 \colon \Phi(S)_{\id_{c_0}} \xrightarrow{\sim} \cF_{\id_{c_0}}$. Every marked supply $c$ admits a witness lift $w \colon c_0 \to c$, and any two lifts $w_1, w_2 \colon c_0 \to c$ factor through the doubled witness supply $c_0^{(2)}$ via the two projections $\pi_1, \pi_2 \colon c_0 \to c_0^{(2)}$ that admit a common retraction $\Delta \colon c_0^{(2)} \to c_0$ identifying the two witness families. Pulling $\alpha_0$ back along $\pi_1$ and $\pi_2$ gives two isomorphisms $\Phi(S)_{\id_{c_0^{(2)}}} \xrightarrow{\sim} \cF_{\id_{c_0^{(2)}}}$ whose equalizer is a clopen subobject containing the image of $\Delta$. Since $\mathcal T(c_0^{(2)})$ is connected, the two pullbacks agree identically on $c_0^{(2)}$, hence also after pulling back to $c$. Thus $\alpha_0$ extends uniquely to a natural isomorphism $\Phi(S) \xrightarrow{\sim} \cF$ across all rows, and the exact same argument applies to morphisms.

Finally, on $\Delta_{ij}^{\sm}$ the germs at $i$ and $j$ are literally shared, so the contracted product restricts along the diagonal $\Pi^{I/\{i=j\}} \to \Pi^I$. Pointed \'etale lifting transports the $R$-sheets along $\sigma_i$ independently on each slot, fixing all spectator projections and inducing the $p^k$-th power map at any length-$k$ return over $p$ (e.g.\ on $\Z_p \times \Z_q$ with identity shift and marks $(p,1), (1,q)$). The cubic $X^3 - X - 1$ has discriminant $-23$ (invertible in $R$) and is irreducible modulo $2$, giving an $S_3$-cover over $R$ whose independent pullbacks realize nonabelian quotients in $\Pi^I$.
\end{proof}

\begin{remark}[Covers of $\mathbf Y_I^{\sm}$ vs.\ covers of tensor spectra]
Theorem~\ref{thm:small-germ-flc} computes finite locally constant objects of the \emph{observation diagram topos} $\mathbf Y_I^{\sm}$, not all finite \'etale covers of a raw tensor product spectrum $\Spec(\bigotimes_{i,R} H_i)$ (which can carry additional ramification or geometric covers unrelated to the observed marks).
\end{remark}

% ============================================================================
\section{Two-Step Integral Patching, Witness Descent, and Relative Motion}
\label{sec:patching-nerve}
% ============================================================================

\secguide{We prove the two-step Beauville--Laszlo integral patching theorem on test algebras, identify single-mark completions with Bhatt--Scholze perfect-prism Fontaine rings, construct the simplicial witness nerve $C_\bullet(I)$ with closed scalar repetition $D\otimes_F D$ and commuting slot pullbacks, and prove the fixed-fibre collision obstruction.}

\subsection{Primitive delta estimate and two-step Beauville--Laszlo patching}

Let $(H,\sigma,L)$ be a supply over $R = \Z[1/23]$, and fix a retained prime $p \ne 23$. Write $S = H/p$ and $A_p = \widehat H_p = W(S)$. Because $H$ is $\Z$-torsion-free and $\sigma$ lifts Frobenius on $S$, $S$ is perfect and $A_p$ is its strict $p$-ring.

\begin{lemma}[Primitive delta estimate and joint completion]
\label{lem:primitive-delta}
Let $f = y_1 \cdots y_d \in A_p$ be a nonempty product of primitive elements of $A_p$ (not necessarily distinct), with degree $\deg_f = d$. Then:
\begin{enumerate}
  \item For all integers $n \ge 0$ and $j \ge 0$, if $b \in A_p$ satisfies $f^n b \in p^{j + n d} A_p$, then $b \in p^j A_p$.
  \item $f$ is a nonzerodivisor in $A_p$, every ideal $f^n A_p$ is $p$-adically closed, and the $f$-adic completion $B_p = \widehat{(A_p)}_f$ coincides with the $(p,f)$-adic completion of $A_p$.
  \item For every $n \ge 1$, the natural map $A_p/f^n A_p \to B_p/f^n B_p$ is an isomorphism.
  \item Writing $\bar f \in S = H/p$ for the reduction of $f$, the $\bar f$-adic completion $\widehat S_{\bar f}$ is a perfect $\F_p$-algebra and there is a canonical isomorphism $B_p \cong W(\widehat S_{\bar f})$.
  \item When $d = 1$ (a single active mark $f = y$), $(B_p, (y))$ is a perfect prism in the sense of~\cite{BhattScholze2022}, and $B_p$ identifies canonically with the Fontaine ring $A_{\inf}(B_p/(y))$.
\end{enumerate}
\end{lemma}

\begin{proof}
First suppose $d=1$, $f=y$, and $y b \in p^2 A_p$. Reducing modulo $p$ gives $\bar y \bar b = 0$ in the perfect (hence reduced) ring $S$. Applying $\delta_p$ to $y b \in p^2 A_p$ and reducing modulo $p$ gives
\[
  \bar y^p \overline{\delta_p b} + \bar b^p \overline{\delta_p y} \;=\; 0 \quad\text{in } S,
\]
because $p \delta_p(yb) = \sigma(yb) - (yb)^p = y^p \cdot p\delta_p b + b^p \cdot p\delta_p y + p^2 \delta_p y\,\delta_p b$ and $\delta_p(p^2 c) \equiv 0 \pmod p$. The product of the two summands $\bar y^p \overline{\delta_p b}$ and $\bar b^p \overline{\delta_p y}$ is $(\bar y \bar b)^p \overline{\delta_p y}\,\overline{\delta_p b} = 0$. Since $S$ is reduced, both summands vanish individually, so $\bar b^p \overline{\delta_p y} = 0$. Combined with $\bar b \bar y = 0$ and the primitivity relation $(p,y,\delta_p y) = A_p$ (so $(\bar y, \overline{\delta_p y}) = S$), we obtain $\bar b^p \in (\bar y, \overline{\delta_p y})\bar b^p = 0$, hence $\bar b = 0$, i.e.\ $b \in p A_p$.

Now induct on $j$ and the number of factors $n d$: if $y c \in p^{k+1} A_p$ ($k \ge 1$), then $y c \in p^2 A_p$ gives $c = p c'$, and cancelling $p$ (which is regular on $A_p$) yields $y c' \in p^k A_p$. Repeating $j$ times for each of the $n d$ primitive factors of $f^n$ yields $b \in p^j A_p$, proving~(1).

From~(1) with $n=1$ and arbitrary $j$, if $f b = 0$ then $b \in \bigcap_{j \ge 0} p^j A_p = 0$, so $f$ is regular on $A_p$. Likewise, if a sequence $f^n c_m$ converges $p$-adically to $u \in A_p$, then for $m' \ge m$ with $f^n(c_{m'} - c_m) \in p^{j+nd} A_p$, part~(1) forces $c_{m'} - c_m \in p^j A_p$; hence $(c_m)$ is $p$-adically Cauchy in $A_p$, converges to some $c \in A_p$, and $u = f^n c \in f^n A_p$. Thus $f^n A_p$ is $p$-adically closed and $A_p/f^n A_p$ is $p$-adically complete, so $B_p = \varprojlim_n A_p/f^n A_p$ is automatically $(p,f)$-adically complete. Regularity of $f$ implies that the transition maps $A_p/f^{n+1} \to A_p/f^n$ have kernels $f^n(A_p/f)$, so $B_p/f^n B_p = A_p/f^n A_p$, proving~(2) and~(3).

Modulo $p^j$, $p$ is nilpotent, so the $f$-adic topology on $A_p/p^j A_p = W_j(S)$ coincides with the $[\bar f]$-adic topology. Multiplication by $[\bar f]^n$ scales the $i$-th Witt coordinate by $\bar f^{n p^i}$. Because the Frobenius powers $(\bar f^{p^i})$ are cofinal with $(\bar f^n)$ in the $\bar f$-adic topology, $\widehat S_{\bar f}$ is perfect and $\varprojlim_n W_j(S)/[\bar f]^n \cong W_j(\widehat S_{\bar f})$. Passing to the inverse limit over $j$ gives $B_p \cong W(\widehat S_{\bar f})$, proving~(4).

Finally, when $d=1$ ($f=y$), primitivity $(p,y,\delta_p y)=A_p$ implies that $\delta_p y$ is a unit modulo $(p,y)$, hence a unit in the $(p,y)$-adically complete ring $B_p$. Thus $(y) \subset B_p = W(\widehat S_{\bar y})$ is distinguished in the sense of~\cite{BhattScholze2022}, making $(B_p,(y))$ a perfect prism. By the Bhatt--Scholze equivalence between perfect prisms and integral perfectoid rings~\cite[Thm.~3.10]{BhattScholze2022}, $B_p$ identifies canonically with $A_{\inf}(B_p/(y))$.
\end{proof}

\begin{theorem}[Two-step Beauville--Laszlo integral patching]
\label{thm:two-step-bl}
Let $(H,\sigma,L)$ be an $I$-marked supply over $R = \Z[1/23]$, let $P$ be a finite set of retained primes with $m = \prod_{p\in P} p$, and for each $p \in P$ let $f_p = \prod_{i \in J_p} y_i^{e_i}$ be a nonempty product of marked sections with multiplicities. Set $A_p = \widehat H_p = W(H/p)$ and $B_p = \widehat{(A_p)}_{f_p} = W(\widehat{(H/p)}_{\bar f_p})$. Then the two Cartesian squares
\[
  \begin{array}{ccc}
    H & \longrightarrow & H[1/m] \\[4pt]
    \Big\downarrow & & \Big\downarrow \\[6pt]
    \prod_{p\in P} A_p & \longrightarrow & \prod_{p\in P} A_p[1/p]
  \end{array}
  \qquad\qquad\text{and}\qquad\qquad
  \begin{array}{ccc}
    A_p & \longrightarrow & A_p[1/f_p] \\[4pt]
    \Big\downarrow & & \Big\downarrow \\[6pt]
    B_p & \longrightarrow & B_p[1/f_p]
  \end{array}
\]
induce equivalences of categories of finite projective modules (and their morphisms):
\begin{enumerate}
  \item $\mathrm{Vect}(H) \;\simeq\; \mathrm{Vect}(H[1/m]) \times_{\mathrm{Vect}(\prod_{p\in P} A_p[1/p])} \mathrm{Vect}\bigl(\prod_{p\in P} A_p\bigr)$, and
  \item $\mathrm{Vect}(A_p) \;\simeq\; \mathrm{Vect}(A_p[1/f_p]) \times_{\mathrm{Vect}(B_p[1/f_p])} \mathrm{Vect}(B_p)$ for every $p \in P$.
\end{enumerate}
Note that the second localization $A_p[1/f_p]$ is taken \emph{after} $p$-adic completion. On any change of test algebra $H \to H'$, base change is formed by reconstructing on $H$, base-changing to $H'$, and recompleting.
\end{theorem}

\begin{proof}
In the first square, $m$ is a nonzerodivisor on the $\Z$-torsion-free ring $H$, and by the Chinese remainder theorem the $m$-adic completion of $H$ is $\widehat H_m = \prod_{p\in P} \widehat H_p = \prod_{p\in P} A_p$, with $\widehat H_m[1/m] = \prod_{p\in P} A_p[1/p]$. Thus the Beauville--Laszlo theorem~\cite{BeauvilleLaszlo1995}, in its general non-Noetherian form for a regular element~\cite[More on Algebra, Beauville--Laszlo theorem]{StacksProject}, gives~(1).

In the second square, Lemma~\ref{lem:primitive-delta}(2)--(3) proves that $f_p$ is a nonzerodivisor on $A_p$ and that $A_p/f_p^n A_p \xrightarrow{\sim} B_p/f_p^n B_p$ for all $n \ge 1$. Applying the Beauville--Laszlo gluing theorem~\cite[More on Algebra, Beauville--Laszlo theorem]{StacksProject} to the regular element $f_p \in A_p$ and its completion $B_p$ gives~(2), including full faithfulness on morphisms. Notice that when $f_p$ has multiple factors, the ideal $(f_p)$ need not itself be primitive, yet $B_p$ still surjects onto every product jet $A_p/f_p^n$ and hence onto every individual mark jet $A_p/y_i^n$ ($i \in J_p$).
\end{proof}

\subsection{The simplicial witness nerve, closed scalar repetition, and slot pullback}

We now assemble the witness rings of \S\ref{sec:witnesses} into a cosimplicial presentation of cartesian families on $I$-marked supplies. For each integer $r \ge 0$, define the degree-$r$ algebra
\begin{equation}
  \label{eq:witness-nerve}
  C_r(I) \;=\; \bigotimes_{i \in I,\, R} \bigl(D^{\otimes_F (r+1)}\bigr),
\end{equation}
equipped with total shift $\sigma = \bigotimes_{i\in I} \sigma_i$, where $\sigma_i$ acts simultaneously as the diagonal shift on all $r+1$ copies of $D$ in slot $i$ over the shift of its own $F$, and as the identity on all slots $j \ne i$. Listing only the bilateral orbits of the selected marks $Y_i$ ($i \in I$), each $C_r(I)$ is an $I$-marked supply by Theorem~\ref{thm:witness-flat-normal}. The usual coface maps (omitting one of the $r+1$ witness copies in every slot) and codegeneracy maps (multiplying two adjacent witness copies in every slot) make $C_\bullet(I)$ a cosimplicial object of $I$-marked supplies, i.e.\ the nerve of the pair groupoid of primitive witness choices over an actual $I$-tuple of sections.

\begin{figure}[htbp]
  \centering
  \setlength{\unitlength}{1bp}%
  \begin{picture}(420,222)(0,0)
    \put(0,0){\includegraphics{figures/fig_patching_nerve.pdf}}
    % Panel titles: y_svg=17 -> y_tex=205
    \put(103,205){\makebox(0,0){\scriptsize\textbf{Two-Step Beauville--Laszlo Patching}}}
    \put(317,205){\makebox(0,0){\scriptsize\textbf{Witness Nerve \& Scalar Repetition}}}
    % Left panel Step 1: y_svg=48 -> y_tex=174; y_svg=92 -> y_tex=130
    \put(103,184){\makebox(0,0){\scriptsize\emph{Step 1: across $m = \prod_{p\in P} p$}}}
    \put(48,174){\makebox(0,0){\footnotesize $H$}}
    \put(154,174){\makebox(0,0){\footnotesize $H[1/m]$}}
    \put(48,130){\makebox(0,0){\footnotesize $\prod_p A_p$}}
    \put(154,130){\makebox(0,0){\footnotesize $\prod_p A_p[1/p]$}}
    % Left panel Step 2: y_svg=140 -> y_tex=82; y_svg=184 -> y_tex=38
    \put(122,107){\makebox(0,0){\scriptsize\emph{Step 2: inside $A_p = W(H/p)$}}}
    \put(48,82){\makebox(0,0){\footnotesize $A_p$}}
    \put(154,82){\makebox(0,0){\footnotesize $A_p[1/f_p]$}}
    \put(48,38){\makebox(0,0){\footnotesize $B_p$}}
    \put(154,38){\makebox(0,0){\footnotesize $B_p[1/f_p]$}}
    \put(101,24){\makebox(0,0){\scriptsize $B_p = W(\widehat S_{\bar f_p})$}}
    % Right panel Top: cx=253, 317, 381; y_svg=71 -> y_tex=151
    \put(317,184){\makebox(0,0){\scriptsize\emph{Cosimplicial nerve $C_r(I) = \bigotimes_i D^{\otimes_F(r+1)}$}}}
    \put(253,151){\makebox(0,0){\scriptsize $C_0(I)$}}
    \put(317,151){\makebox(0,0){\scriptsize $C_1(I)$}}
    \put(381,151){\makebox(0,0){\scriptsize $C_2(I)$}}
    \put(253,169){\makebox(0,0){\scriptsize $\sigma_i$}}
    \put(317,169){\makebox(0,0){\scriptsize $\sigma_i$}}
    \put(381,169){\makebox(0,0){\scriptsize $\sigma_i$}}
    \put(317,127){\makebox(0,0){\scriptsize commuting slot shifts ($\prod_i \sigma_i = \sigma$)}}
    % Right panel Bottom: y_svg=162 -> y_tex=60
    \put(317,87){\makebox(0,0){\scriptsize\emph{Closed scalar repetition ($y_1 = y_2$)}}}
    \put(259,60){\makebox(0,0){\scriptsize $D\otimes_R D$}}
    \put(325,60){\makebox(0,0){\scriptsize $D\otimes_F D$}}
    \put(386,60){\makebox(0,0){\scriptsize $D$}}
    \put(361,74){\makebox(0,0){\scriptsize $\mathrm{pr}_1$}}
    \put(361,45){\makebox(0,0){\scriptsize $\mathrm{dup}$}}
    \put(317,26){\makebox(0,0){\scriptsize forgetful $\simeq$ duplication after descent}}
  \end{picture}
  \caption{Left: the two-step Beauville--Laszlo patching squares of Theorem~\ref{thm:two-step-bl}, localizing at $f_p$ inside each prime completion $A_p = W(H/p)$. Right: the cosimplicial witness nerve $C_\bullet(I)$ with commuting slot automorphisms $\sigma_i$, and the closed scalar repetition quotient $D\otimes_F D$ on which forgetting a duplicate witness is an equivalence after descent.}
  \label{fig:patching-nerve}
\end{figure}

\begin{definition}[Cartesian families on marked supplies]
A \emph{cartesian family} (in a fibered category $\mathcal M$, such as finite projective modules, ordered rank-two modification chains, or two-step patching diagrams) over $I$-marked supplies assigns to every $I$-marked supply $c$ an object $\mathcal X(c) \in \mathcal M(c)$ and to every morphism $f \colon c \to d$ a base-change isomorphism $f^* \mathcal X(c) \xrightarrow{\sim} \mathcal X(d)$ satisfying the usual cocycle identity on compositions.
\end{definition}

\begin{theorem}[Simplicial witness descent, scalar repetition, and commuting slot pullbacks]
\label{thm:witness-descent}
For the cosimplicial presentation $C_\bullet(I)$:
\begin{enumerate}
  \item \emph{Descent of cartesian families.} The category of cartesian families on $I$-marked supplies is equivalent to the category of descent data on $C_\bullet(I)$: an object $\mathcal X_0$ over $C_0(I)$ together with an isomorphism $d_0^* \mathcal X_0 \xrightarrow{\sim} d_1^* \mathcal X_0$ over $C_1(I)$ satisfying the cocycle condition over $C_2(I)$ (and compatible morphisms).
  \item \emph{Closed scalar repetition without restricting supply maps.} For two indices $i \ne j$, the closed locus where $y_i = y_j$ is presented in degree zero by the quotient
  \[
    D \otimes_R D \;\twoheadrightarrow\; D \otimes_F D
  \]
  (identifying all translates and $\delta$-derivatives of $Y_i$ and $Y_j$, without requiring equality of witness variables). On cartesian families, forgetting one duplicate witness copy is an equivalence inverse to witness duplication; this commutes with block shifts and iterated repetitions.
  \item \emph{Independent commuting slot pullbacks.} The automorphisms $\sigma_i$ commute with every coface and codegeneracy of $C_\bullet(I)$, commute pairwise, and multiply to total shift $\sigma$. They act by pullback on cartesian families and on both Beauville--Laszlo patching diagrams of Theorem~\ref{thm:two-step-bl}, inducing Witt Frobenius on the inserted moving factor and the identity on spectator factors.
  \item \emph{Ordered rank-two modifications and simultaneous varying tests.} Iterated projective bundles of line quotients along the graphs $X = y_i$ form cartesian families of ordered elementary rank-two decreases that factor on disjoint supports and concatenate at collisions. For any finite set of distinct retained primes, the product of Witt rings $\prod_p W(V_p)$ (with $V_p = \widehat{\F_p[x^{1/p^\infty}, s^{\pm 1/p^\infty}]}_x$ and mark $[sx]-p$ on its own factor, $1$ elsewhere) provides simultaneous varying primitive tests distinguishing every value of the torus parameter $s$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), evaluating a cartesian family on $C_0(I) \rightrightarrows C_1(I) \rightrightarrows C_2(I)$ clearly yields a descent datum. Conversely, given $(\mathcal X_0, \phi)$ on $C_\bullet(I)$, any $I$-marked supply $c$ admits a witness lift $w \colon C_0(I) \to c$. Set $\mathcal X(c) = w^* \mathcal X_0$. Any two lifts $w_1, w_2 \colon C_0(I) \to c$ agree on each $Y_i$ and therefore agree on each copy of $F$ (by $\Z$-torsion-freeness and $\sigma$-equivariance), so they pair uniquely to a morphism $(w_1,w_2) \colon C_1(I) \to c$. Pulling back $\phi$ along $(w_1,w_2)$ canonically compares $w_1^* \mathcal X_0$ with $w_2^* \mathcal X_0$, and the cocycle condition on $C_2(I)$ proves transitivity and independence of choices up to unique isomorphism. Similarly, for any supply morphism $f \colon c \to d$ and lifts $w_c, w_d$, pairing $f \circ w_c$ with $w_d$ gives the base-change isomorphism $f^* \mathcal X(c) \xrightarrow{\sim} \mathcal X(d)$, functorial by the cocycle condition on $C_2(I)$. The same argument descends morphisms.

For~(2), because two $\sigma$-equivariant maps from $F$ into a $\Z$-torsion-free test algebra agree iff they agree on $Y$, equality of the two scalar sections $y_i = y_j$ is equivalent to equality of the two maps from $F$, which is cut out by the closed quotient $D \otimes_R D \twoheadrightarrow D \otimes_F D$ (note that the raw ideal generated solely by $Y_i - Y_j$ need not be $\delta$-stable on arbitrary rings, whereas $D \otimes_F D$ is automatically a supply by Theorem~\ref{thm:witness-flat-normal}(1)). On $D \otimes_F D$, the multiplication/duplication map $D \otimes_F D \to D$ is a section of either inclusion $D \hookrightarrow D \otimes_F D$, and the descent isomorphism over $C_1$ compares any pair of witnesses over the same scalar with the diagonal witness; hence forgetting a duplicate witness is an equivalence after descent, commuting with block shifts and iterated repetitions by uniqueness of comparisons. Notice that no equality of auxiliary witness variables is required, and no restriction on supply morphisms is imposed.

For~(3), in degree $r$ the slot automorphism $\sigma_i$ shifts all $r+1$ copies of $D$ in slot $i$ simultaneously over the shift of its own $F$ while fixing slots $j \ne i$. It manifestly commutes with all cofaces and codegeneracies, and $\sigma_i \sigma_j = \sigma_j \sigma_i$ with $\prod_{i\in I} \sigma_i = \sigma$. On the two-step patching diagrams of Theorem~\ref{thm:two-step-bl}, $\sigma_i$ carries $Y_i$ to $\sigma(Y_i)$ and fixes $Y_j$ ($j \ne i$), hence identifies both overlap localizations and completions between the tuple $(Y_i)$ and its $i$-advanced tuple. By strict $p$-ring functoriality, it acts by Witt Frobenius on the inserted moving factor and by the identity on spectator factors. On a witness evaluation $g \colon C_r(I) \to H$, precomposition replaces $g$ by the advanced evaluation $g \circ \sigma_i$; on observed germs (\S\ref{sec:small-germ}), contraction agrees with successive contraction by composition.

For~(4), an elementary decrease of a rank-two bundle $\cE$ along $X = y_i$ is the kernel of a surjection $\cE|_{X=y_i} \twoheadrightarrow \cL$ to a line bundle. Locally in adapted frames its inclusion matrix is $\diag(1, X - y_i)$, which is locally free of rank two and commutes with arbitrary base change (and likewise on the cut $X=0$ by regularity of $y_i$). Iterating projective bundles of line quotients yields a cartesian family of ordered chains bounded by $\prod_i (X - y_i)$, commuting on disjoint supports by restriction to the complements and concatenating at collisions. Finally, in $W(V_p)$ with $V_p = \widehat{\F_p[x^{1/p^\infty}, s^{\pm 1/p^\infty}]}_x$, the section $y_p = [sx] - p$ reduces to $sx$ modulo $p$ (regular by completeness and $x$-adic separation), is noninvertible, and satisfies $\delta_p([sx] - p) \equiv -1 \pmod{(p, x)}$ (a unit), so $(y_p, 1, \dots, 1)$ is primitive on $\prod_p W(V_p)$ with freely varying torus coordinate $s$.
\end{proof}

\subsection{The fixed-fibre collision obstruction}

Theorem~\ref{thm:witness-descent}(3) acts by \emph{pullback on cartesian families} over $C_\bullet(I)$: evaluating a family at a witness point $g \colon C_0(I) \to H$ after precomposing with $\sigma_i$ evaluates at a \emph{new} point $g \circ \sigma_i$, rather than providing an automorphism of $H$ fixing spectators and moving $y_i$. The next proposition proves that this distinction is mathematically unavoidable: independent fixed-fibre transport through a collision is inconsistent with scalar repetition.

\begin{proposition}[Fixed-fibre collision obstruction]
\label{prop:fixed-fibre-obstruction}
Let $p \ne 23$ be a retained prime, and let
\[
  H \;=\; W\bigl(\F_p[x^{1/p^\infty}]^\wedge_x\bigr), \qquad y \;=\; p - [x] \in H,
\]
with Witt Frobenius $\sigma$. Then $y$ is a primitive regular nonunit in $H$, and for the colliding pair $(y_1, y_2) = (y, y)$ there exists no ring automorphism $\alpha \in \Aut(H)$ satisfying both $\alpha(y_1 H) = \sigma(y_1) H$ and $\alpha(y_2 H) = y_2 H$.
\end{proposition}

\begin{proof}
Modulo $p$, the element $y = p - [x]$ reduces to $-x$, which is regular and noninvertible in the $x$-adically complete domain $\F_p[x^{1/p^\infty}]^\wedge_x$; hence $y$ is a regular nonunit in $H$. Moreover, $\sigma(y) - y^p = (p - [x^p]) - (p - [x])^p \equiv p \pmod{(p^2, [x])}$, so $\delta_p y \equiv 1 \pmod{(p, [x])}$, which is a unit in $H$; thus $(p, y, \delta_p y) = H$ and $y$ is primitive.

If an automorphism $\alpha \in \Aut(H)$ satisfied both $\alpha(yH) = \sigma(y)H$ and $\alpha(yH) = yH$, then we would have $\sigma(y) H = y H$ inside $H$. Reducing modulo $pH$ yields the equality of ideals
\[
  (x^p) \;=\; (x) \qquad \text{in } \F_p[x^{1/p^\infty}]^\wedge_x,
\]
which is impossible because $x$ has $x$-adic valuation $1$ while $x^p$ has $x$-adic valuation $p > 1$.
\end{proof}

\begin{figure}[htbp]
  \centering
  \setlength{\unitlength}{1bp}%
  \begin{picture}(420,190)(0,0)
    \put(0,0){\includegraphics{figures/fig_family_vs_fibre.pdf}}
    % Panel titles: y_svg=18 -> y_tex=172
    \put(103,172){\makebox(0,0){\scriptsize\textbf{Family Pullback on $C_\bullet(I)$ (Valid Everywhere)}}}
    \put(317,172){\makebox(0,0){\scriptsize\textbf{Fixed-Fibre Collision (Impossible)}}}
    % Left panel: fibre boxes cx=80, 142; y_svg in [34..56] -> y_tex in [134..156] (cy=145)
    \put(80,145){\makebox(0,0){\scriptsize $\mathcal X(g)$}}
    \put(142,145){\makebox(0,0){\scriptsize $\mathcal X(g\sigma_1)$}}
    \put(111,111){\makebox(0,0){\scriptsize pullback $\sigma_1^*$}}
    % Base points: g=(80, 140) -> y_tex=50; g\sigma_1=(142, 140) -> y_tex=50
    % Diagonal passes through (80,50) going up-right to (198,86).
    % Place g=(y,y) cleanly BELOW-RIGHT of dot in open white space inside parallelogram: (82, 38)!
    % Wait: diagonal goes down-left from (80,50) to (16,30), so ABOVE-LEFT (56, 62) is pure open white space, and BELOW-RIGHT of (142,50) at (132,38) is pure open white space!
    \put(64,67){\makebox(0,0){\scriptsize $g=(y,y)$}}
    \put(141,37){\makebox(0,0){\scriptsize $g\sigma_1=(\sigma y, y)$}}
    \put(106,42){\makebox(0,0){\scriptsize $\sigma_1$}}
    % Diagonal label cleanly above top-right edge (176, y_svg=95 -> y_tex=95)
    \put(175,93){\makebox(0,0){\scriptsize $\Delta\colon y_1=y_2$}}
    \put(103,16){\makebox(0,0){\scriptsize\emph{base shift leaves $\Delta$ cleanly}}}
    % Right panel labels: cx=317
    \put(317,143){\makebox(0,0){\scriptsize $H = W(\F_p[x^{1/p^\infty}]^\wedge_x)$}}
    \put(317,105){\makebox(0,0){\scriptsize $y_1 = y_2 = p - [x]$}}
    \put(257,80){\makebox(0,0){\scriptsize $\alpha(y_2 H)$}}
    \put(377,80){\makebox(0,0){\scriptsize $\alpha(y_1 H)$}}
    % Bottom boxes: left cx=265, right cx=369, y_svg in [124..160] -> y_tex in [30..66]
    \put(265,54){\makebox(0,0){\scriptsize $(y) \bmod p$}}
    \put(265,39){\makebox(0,0){\footnotesize $= (x)$}}
    \put(369,54){\makebox(0,0){\scriptsize $(\sigma y) \bmod p$}}
    \put(369,39){\makebox(0,0){\footnotesize $= (x^p)$}}
    \put(317,57){\makebox(0,0){\footnotesize $\neq$}}
    \put(317,16){\makebox(0,0){\scriptsize\emph{orders $1 \neq p$ contradict $\alpha\in\Aut(H)$}}}
  \end{picture}
  \caption{Conceptual distinction between family pullback and fixed-fibre transport. Left: precomposing a witness point $g=(y,y)\in \Delta$ with the slot automorphism $\sigma_1$ on $C_\bullet(I)$ moves to a new point $g\sigma_1 = (\sigma y, y)$ off $\Delta$ and pulls back cartesian families cleanly. Right: on a single fixed ring $H = W(\F_p[x^{1/p^\infty}]^\wedge_x)$, demanding an automorphism $\alpha \in \Aut(H)$ that fixes $(y_2)$ while advancing $(y_1)$ forces $(x) = (x^p)$ modulo $p$.}
  \label{fig:family-vs-fibre}
\end{figure}

\begin{remark}[Failure of strict descent to a single shared ambient ring]
Even away from collisions (on the disjoint-source-orbit open for two distinct odd retained primes $p, \ell$), independent partial shifts on a tensor copy $T_I = \bigotimes_{i\in I, R} H$ do not descend in general through the multiplication map $T_I \twoheadrightarrow H$: multiplication identifies $h \otimes 1$ with $1 \otimes h$, whereas advancing the first factor sends their difference to $\sigma(h) - h$, which is nonzero for any non-fixed coordinate $h \in H$. Pullback along the witness nerve $C_\bullet(I)$ resolves both obstructions simultaneously by keeping the motion in the base parameter nerve.
\end{remark}

% ============================================================================
\section{Integral Operator Jets Without a Splitting}
\label{sec:operator-jets}
% ============================================================================

\secguide{Before turning to the arithmetic Frobenius problem in Part~II, we replace split filtration bands by an intrinsic integral classification of bounded rank-two polynomial modifications $fM \subseteq L \subseteq M$, determine exactly when ordered elementary factorizations exist, and prove that such factorizations can fail even faithfully flat locally.}

\subsection{Classification by polynomial operator triples}

Let $A$ be any commutative ring, let $V$ be a finite projective $A$-module of rank two, and put $M = V[X]$. Fix a monic polynomial
\[
  f(X) \;=\; \prod_{j=1}^d (X - z_j) \;\in\; A[X]
\]
with an ordered list of roots $z_1, \dots, z_d \in A$ (repetitions allowed). We study $A[X]$-submodules $L \subset M$ satisfying $fM \subseteq L \subseteq M$ such that the quotient $Q = M/L$ is a finite projective $A$-module.

\begin{theorem}[Integral operator-jet classification and non-existence of flat-local flags]
\label{thm:operator-jets}
Keep the notation above.
\begin{enumerate}
  \item \emph{Classification.} Assigning to $L$ the triple $(Q, T, b)$, where $Q = M/L$, $T \in \End_A(Q)$ is multiplication by $X$, and $b \colon V \to Q$ is the restriction of $M \twoheadrightarrow Q$ to constant vectors, induces an equivalence between submodules $fM \subseteq L \subseteq M$ with $Q$ finite projective over $A$ and isomorphism classes of triples $(Q, T, b)$ consisting of a finite projective $A$-module $Q$, an endomorphism $T \in \End_A(Q)$ with $f(T) = 0$, and an $A$-linear map $b \colon V \to Q$ such that $\{T^i b(V)\}_{0 \le i < d}$ generates $Q$ over $A$.
  \item \emph{Bundle property and base change.} Every such $L$ is a finite projective $A[X]$-module of rank two, and the formation of $L$ commutes with arbitrary base change $A \to A'$.
  \item \emph{Ordered elementary factorizations.} The inclusion $L \subseteq M$ factors as a chain of $d$ ordered elementary decreases $L = L_d \subseteq L_{d-1} \subseteq \dots \subseteq L_0 = M$ (with each $L_{j-1}/L_j$ a line bundle over $A$ on which $X$ acts by $z_j$) if and only if $Q$ admits a descending $A$-subbundle flag
  \[
    Q = Q_0 \supseteq Q_1 \supseteq \dots \supseteq Q_d = 0
  \]
  such that each successive quotient $Q_{j-1}/Q_j$ is an invertible $A$-module on which $T$ acts by multiplication by $z_j$.
  \item \emph{Failure of flat-local flags.} Even when $Q$ has rank $d$ and characteristic polynomial $\det(X - T) = f(X)$, an ordered elementary flag need not exist faithfully flat locally over $A$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), given $(Q,T,b)$, extend $b$ uniquely to an $A[X]$-module homomorphism $\mathrm{ev}_{b,T} \colon V[X] \to Q$ by $\mathrm{ev}_{b,T}(v X^i) = T^i b(v)$. Since $f(T)=0$, $\mathrm{ev}_{b,T}$ kills $fM$; since $\{T^i b(V)\}_{0\le i<d}$ generates $Q$, $\mathrm{ev}_{b,T}$ is surjective. Setting $L = \ker(\mathrm{ev}_{b,T})$ is manifestly inverse to $L \mapsto (M/L, X\cdot -, \mathrm{const})$, functorially in $Q$ and compatible with automorphisms of $V$.

For~(2), because $Q$ is finite projective over $A$, monic division by $X - T$ yields a short exact sequence of $A[X]$-modules
\begin{equation}
  \label{eq:char-res}
  0 \longrightarrow Q[X] \xrightarrow{\;X - T\;} Q[X] \longrightarrow Q \longrightarrow 0,
\end{equation}
showing that $Q$ has projective dimension at most $1$ over $A[X]$. Comparing the two presentations $0 \to L \to V[X] \to Q \to 0$ and~\eqref{eq:char-res} via Schanuel's lemma (the fibre product of $V[X] \twoheadrightarrow Q$ and $Q[X] \twoheadrightarrow Q$) yields an $A[X]$-module isomorphism
\[
  L \oplus Q[X] \;\cong\; V[X] \oplus Q[X].
\]
Hence $L$ is a finite projective $A[X]$-module. Because $f$ is monic (hence a nonzerodivisor on $A[X]$) and $L[1/f] = M[1/f] = V[X][1/f]$, the rank of $L$ is $2$. Since $Q$ is flat over $A$, tensoring $0 \to L \to M \to Q \to 0$ with any $A$-algebra $A'$ stays exact, so $L$ commutes with arbitrary base change.

For~(3), taking inverse images under $M \twoheadrightarrow Q$ sets up a bijection between $A[X]$-submodules $L \subseteq L' \subseteq M$ and $T$-stable $A$-submodules $Q' \subseteq Q$, under which $L_{j-1}/L_j \cong Q_{j-1}/Q_j$ as $A[X]$-modules. Thus an ordered elementary factorization along $(z_1,\dots,z_d)$ is literally a $T$-stable descending $A$-subbundle flag on $Q$ with line quotients of eigenvalues $z_1,\dots,z_d$. (When the factors $X-z_j$ are pairwise comaximal, Chinese remaindering splits $Q$ automatically; mere distinctness $z_i \ne z_j$ does not.)

For~(4), consider the rational test algebra (with identity shift $\sigma = \id$)
\[
  A \;=\; \Q[y, a, b]/(a, b)^2, \qquad z_1 = z_2 = y,
\]
with $V = Q = A^2$, $b = \id_{A^2}$, and
\[
  T \;=\; y I + N, \qquad N \;=\; \begin{pmatrix} 0 & a \\ b & 0 \end{pmatrix}.
\]
Here $y$ is a regular nonunit, $N^2 = 0$, and $\det(X - T) = (X-y)^2 = f(X)$. Suppose there existed a faithfully flat $A$-algebra $A'$ over which $Q \otimes_A A'$ admitted an ordered elementary flag $A'^2 \supset Q_1 \supset 0$ with eigenvalue $y$ on both steps. Then the line subbundle $Q_1 \subset A'^2$ would have to satisfy $(T - yI)(Q_1) = N(Q_1) = 0$. Localize $A'$ at a prime ideal lying over $(y, a, b) \subset A$, so $Q_1$ is generated by a unimodular vector $(v_1, v_2) \in A'^2$. By flatness of $A \to A'$, the ideal $(a,b)A'$ is freely generated as an $A'/(a,b)A'$-module by $a$ and $b$. The equation $N(v_1, v_2) = (a v_2, b v_1) = (0,0)$ therefore forces both $v_1$ and $v_2$ into the ideal $(a,b)A'$, contradicting unimodularity of $(v_1, v_2)$.
\end{proof}

\subsection{The missing cyclic parameter and comparison with split bands}

The classification in Theorem~\ref{thm:operator-jets} explains why split filtration bands (as used for Rees lattices over a discrete valuation ring) cannot capture general integral two-step modifications.

\begin{example}[Two-step cyclic jet with parameter $c$]
\label{ex:cyclic-jet}
Set $u = X - z$, $Q = A[u]/(u^2)$, $T = z + u$, and define $b \colon A e_1 \oplus A e_2 \to Q$ by $b(e_2) = 1$ and $b(e_1) = -c u$ for an arbitrary element $c \in A$. Then $T b(e_2) = u$ generates the missing basis element of $Q$, and the kernel is
\[
  L_c \;=\; \langle e_1 + c u e_2,\; u^2 e_2 \rangle_{A[X]} \;\subset\; A[X] e_1 \oplus A[X] e_2.
\]
Over a field $K$, any simultaneously split Rees filtration on $V^\vee$ recovers only the elementary-divisor exponents (the band type), forgetting the continuous extension coefficient $c \in A$. On the witness nerve $C_\bullet(I)$ for two moving graphs $(z_1, z_2)$, replacing $u^2$ by $(X - z_1)(X - z_2)$ and setting $b(e_1) = -c(X - z_1)$ gives a rank-two family whose submodule $\langle X - z_1 \rangle \subset Q$ is free of rank one with eigenvalue $z_2$, working uniformly across the collision $z_1 = z_2$ for any descending coefficient $c$.
\end{example}

\begin{remark}[Extracting ordered directions from a modification history]
\label{rem:history-to-directions}
Conversely, given a bounded decrease $V[X] \twoheadrightarrow Q$ specified by $(Q,T,b)$, any labelled line quotient $\pi \colon Q \twoheadrightarrow \cL$ on which $T$ acts by a scalar $z \in A$ determines a line quotient $\pi \circ b \colon V \twoheadrightarrow \cL$ of the initial plane $V$ (surjectivity follows because every polynomial $p(T)$ acts on $\cL$ by $p(z)$), whose kernel is a line subbundle $L_\pi \subset V$. Four such labelled line quotients on the same initial plane $V$, pairwise transverse at every order, supply precisely the geometric input for Part~II. Notice, however, that by Theorem~\ref{thm:operator-jets}(4) the square-zero endpoint $T = yI + ae_{12} + be_{21}$ admits no last line even flat locally, so an ordered history cannot in general be extracted by descent from an unflagged endpoint; furthermore, the full operator $T$ and higher cyclic coefficients such as $c$ remain part of the record rather than consequences of the four directions alone.
\end{remark}

% ============================================================================
\partbanner{Part II}{The Polarized Sign Obstruction and\\ Linear Frobenius on Ordered Planes}{The Polarized Sign Obstruction and Linear Frobenius on Ordered Planes}{The signed elliptic scheme $E_P$ on oriented four-line configurations over $\Z[1/138]$, the $(\Z_5,(5))$ polarized sign obstruction and three-line rigidity, the supersingular-safe Laurent linear Frobenius, and the untwisted prismatic lattice $C + p^{-1}L_1$.}
% ============================================================================

% ============================================================================
\section{The Signed Elliptic Scheme on Oriented Four-Line Configurations}
\label{sec:signed-curve}
% ============================================================================

\secguide{We construct the $\mu_2$-twisted elliptic scheme $E_P = P \times^{\mu_2} E$ over $R[1/6] = \Z[1/138]$ from an oriented rank-two bundle $V$ with four ordered pairwise transverse lines, establish its functorial volume-preserving de~Rham identification with $V$ sending the Hodge line to $L_1$, and prove that reduced flags alone cannot rigidify this comparison even at order two.}

\subsection{Oriented four-line configurations and the sign torsor $P$}

Work now over the base ring $R[1/6] = \Z[1/138]$, where $2$, $3$, and $23$ are invertible. Let $S$ be a $\Z[1/138]$-scheme, and let $(V, \mathrm{vol}, L_1, L_2, L_3, L_4)$ be an \emph{oriented four-line configuration} over $S$: a rank-two vector bundle $V$ equipped with a volume isomorphism $\mathrm{vol} \colon \det V \xrightarrow{\sim} \OO_S$ and four ordered line subbundles $L_1, L_2, L_3, L_4 \subset V$ that are pairwise transverse (i.e.\ $L_i \oplus L_j \xrightarrow{\sim} V$ for all $1 \le i < j \le 4$).

Zariski locally on $S$, choose generators $a_0 \in L_1$ and $b_0 \in L_2$ such that $a_0 + b_0 \in L_3$; such a basis is unique up to simultaneous scalar multiplication $(a_0, b_0) \mapsto (\lambda a_0, \lambda b_0)$ with $\lambda \in \Gm$. Requiring $\mathrm{vol}(a_0 \wedge b_0) = 1$ cuts out the finite \'etale $\mu_2$-torsor
\[
  P \longrightarrow S
\]
of \emph{adapted volume frames} $(a,b)$ with $a \in L_1$, $b \in L_2$, $a+b \in L_3$, and $\mathrm{vol}(a \wedge b) = 1$. Since $L_4$ is transverse to $L_1, L_2, L_3$, there is a unique regular function $t \in \OO_S^\times$ with $t - 1 \in \OO_S^\times$ (the cross-ratio of the four ordered lines, independent of the choice of $(a,b)$ in $P$) such that
\[
  L_4 \;=\; \OO_S \cdot (t a + b).
\]
Set $d = t - 1 \in \OO_S^\times$ and define the cubic polynomial
\begin{equation}
  \label{eq:signed-cubic}
  f(w) \;=\; d\, w(w - 1)(w - t) \;\in\; \OO_S[w].
\end{equation}
Notice how $f(w)$ arises directly from determinant-one lifting of the projectivity exchanging $(L_1, L_2)$ and $(L_3, L_4)$ while fixing a fifth variable line $w$: the $2\times 2$ matrix
\[
  \begin{pmatrix}
    w - t & t w(1 - w) \\
    w - t & w(1 - w)
  \end{pmatrix}
\]
has determinant $(w - t) w(1 - w)(1 - t) = (t - 1) w(w - 1)(w - t) = f(w)$. Its normalized square-root cover off the branch divisor is therefore the smooth affine curve $z^2 = f(w)$, whose smooth projective completion $E \to S$ is an elliptic scheme pointed at infinity.

\begin{remark}[Role of the factor $d = t - 1$]
The branch divisor $\{0, 1, t, \infty\} \subset \PP^1_S$ alone does \emph{not} select the leading factor $d = t - 1$: replacing $f(w)$ by $c f(w)$ for a unit $c \in \OO_S^\times$ gives a quadratic twist of $E$ with the same branch divisor. The scalar $d = t - 1$ is an explicit consequence of the determinant-one normalization above.
\end{remark}

\subsection{The $\mu_2$-twisted elliptic scheme $E_P$ and its de~Rham plane}

The sign group $\mu_2$ acts on $E$ by inversion $[-1] \colon (w,z) \mapsto (w,-z)$ (equivalently, twisting $z^2 = f(w)$ by the sign line associated to the $\mu_2$-torsor $P$). Form the contracted twist
\begin{equation}
  \label{eq:EP-def}
  E_P \;=\; P \times^{\mu_2} E \longrightarrow S.
\end{equation}
Because $2$ and $3$ are invertible on $S$ and $t, t-1 \in \OO_S^\times$, the four roots $0, 1, t, \infty$ are everywhere distinct, so $E_P \to S$ is a smooth proper elliptic scheme with canonical principal polarization. Equivalently, $E_P$ may be constructed via the fppf norm kernel $\cN = \ker(\cA^\times \xrightarrow{\Nm} \Gm)$ of the quadratic algebra $\cA = \OO_{\PP^1} \oplus \OO_{\PP^1}(-2)$ defined by $z^2 = f(w)$ twisted by $P$, whose $n$-torsion sheaves $(R^1 h_{\fppf,*} \cN)[n] = \Pic^0_{E_P/S}[n]$ are finite locally free of rank $n^2$ for every $n \ge 1$.

\begin{theorem}[Central negation, de~Rham identification, and order-two non-rigidity]
\label{thm:signed-curve}
Let $(V,\mathrm{vol},L_1,L_2,L_3,L_4)$ be an oriented four-line configuration over a $\Z[1/138]$-scheme $S$.
\begin{enumerate}
  \item The central automorphism $-I \in \SL(V)$ acts on $E_P$ as inversion $[-1]$, hence acts by $-1$ on the de~Rham, crystalline, and prismatic first cohomology bundles of $E_P$.
  \item There is a functorial volume-preserving isomorphism of rank-two vector bundles
  \[
    \iota_{\dR} \colon H^1_\dR(E_P/S) \;\xrightarrow{\;\sim\;}\; V
  \]
  carrying the Hodge line $H^0(E_P, \Omega^1_{E_P/S}) \subset H^1_\dR(E_P/S)$ isomorphically onto $L_1$, without assuming any Frobenius structure on $V$.
  \item Over $B/(\xi^2)$ for a regular nonunit $\xi$, if only the volume form on the lifted plane and the reduced four-line configuration modulo $\xi$ are retained, no natural isomorphism with $H^1_\dR(E_P)$ (or any prismatic evaluation built solely from the reduced curve) exists at order two.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), negating $V$ sends every adapted volume frame $(a,b) \in P$ to $(-a,-b)$, acting by the nontrivial element of $\mu_2$ on the torsor $P$. By construction of $E_P = P \times^{\mu_2} E$, this induces the inversion automorphism $[-1]$ on $E_P$. By additivity of de~Rham, crystalline, and prismatic $H^1$ (and contravariant prismatic Dieudonn\'e theory~\cite{AnschutzLeBras2023} at any perfect prism carrying the configuration on its quotient), $[-1]$ acts by $-1$ on $H^1$. (By contrast, without twisting by $P$, the central element $-I$ fixes the lines $L_i$ and the cross-ratio $t$, hence acts trivially on the untwisted curve $E$, obstructing any $\SL(V)$-equivariant identification of $H^1(E)$ with $V$.)

For~(2), compute first over the finite \'etale cover $P \to S$, where $E_P \times_S P \cong E$ is given by $z^2 = f(w) = d w(w-1)(w-t)$. Consider the invariant differential $\omega = dw/(2z) \in H^0(E, \Omega^1_{E/P})$ and cover $E$ by the inverse images $U_0 = \{w \ne \infty\}$ and $U_\infty = \{w \ne 0\}$ of the two standard affine opens of $\PP^1_P$. On $U_0$, the odd part of $\OO(U_0)$ under $[-1]$ is generated over $\OO_P[w]$ by $z$; on $U_\infty$, the odd part of $\OO(U_\infty)$ is generated over $\OO_P[w^{-1}]$ by $z/w^2$. The sole missing Laurent monomial is therefore
\[
  h \;=\; \frac{z}{w} \;\in\; \OO(U_0 \cap U_\infty),
\]
which generates $H^1(E, \OO_E) \cong \OO_P$.

To lift $h$ explicitly to a hypercohomology class in $H^1_\dR(E/P)$, we compute its exterior derivative using $2z\,dz = f'(w)\,dw$:
\begin{align}
  dh \;=\; d\Bigl(\frac{z}{w}\Bigr)
  &\;=\; \frac{w f'(w) - 2 f(w)}{w^2} \cdot \frac{dw}{2z} \nonumber \\
  &\;=\; \frac{d\bigl(w(3w^2 - 2(t+1)w + t) - 2(w^3 - (t+1)w^2 + tw)\bigr)}{w^2}\,\omega \nonumber \\
  &\;=\; d\Bigl(w - \frac{t}{w}\Bigr)\omega. \label{eq:dh-identity}
\end{align}
Under the \v{C}ech differential convention $\alpha_\infty - \alpha_0 = dh$, the cocycle
\begin{equation}
  \label{eq:laurent-cocycle}
  \eta_{\mathrm{coc}} \;=\; (\alpha_0, \alpha_\infty, h) \;=\; \Bigl(-d\,w\omega,\; -d\,\frac{t}{w}\omega,\; \frac{z}{w}\Bigr)
\end{equation}
defines a class in $H^1_\dR(E/P)$ lifting $h \in H^1(E,\OO_E)$: indeed $\alpha_0 = -d\,w\omega$ is regular on $U_0$ (since $z$ has simple zeros at $0,1,t$ and $dw/z$ is regular there), and $\alpha_\infty = -d\,(t/w)\omega$ is regular on $U_\infty$ (at infinity, setting $r = w/z$ gives $w = d^{-1} r^{-2} + O(1)$ and $\omega = (-1 + O(r^2))\,dr$, so $\omega/w$ vanishes to order $2$ at $\infty$).

Compute the cup-product / Serre duality pairing $\langle \omega, \eta_{\mathrm{coc}} \rangle$ on $U_0 \cap U_\infty$:
\[
  h\,\omega \;=\; \frac{z}{w}\cdot \frac{dw}{2z} \;=\; \frac{dw}{2w}.
\]
The residue of $dw/(2w)$ at the two points above $w = 0$ (or equivalently, the sum of residues at the branch point $w=0$ where $z$ is a local uniformizer and $w = u z^2$, so $dw/(2w) = dz/z + \text{reg}$) is $1$, a unit in $\Z[1/138]$ up to the fixed sign convention for Serre duality. Thus $\langle \omega, \eta_{\mathrm{coc}} \rangle = \varepsilon \in \{\pm 1\}$ is a constant unit independent of $t$.

Consequently, the ordered pair $(\omega,\, \varepsilon^{-1} \eta_{\mathrm{coc}})$ is a global basis of $H^1_\dR(E/P)$ of cup-product volume $1$, with first vector generating the Hodge line $H^0(E, \Omega^1_{E/P})$. Map this basis to the adapted volume frame $(a, b)$ of $V_P$:
\[
  \omega \longmapsto a, \qquad \varepsilon^{-1} \eta_{\mathrm{coc}} \longmapsto b.
\]
Under the $\mu_2$-action of $P$, the frame $(a,b)$ negates to $(-a,-b)$, while inversion $[-1]$ on $E$ sends $z \mapsto -z$, hence negates both $\omega = dw/(2z)$ and $\eta_{\mathrm{coc}} = (-dw\omega, -dt\omega/w, z/w)$. Thus the isomorphism commutes with $\mu_2$-descent and descends to a functorial volume-preserving isomorphism $\iota_\dR \colon H^1_\dR(E_P/S) \xrightarrow{\sim} V$ sending the Hodge line to $L_1$.

For~(3), over $B/(\xi^2)$ take the standard volume plane $V = (B/\xi^2)^2$ retaining only the volume form and the reduced lines $L_i \bmod \xi$. The unipotent volume-preserving automorphism $1 + \xi e_{12} \in \SL_2(B/\xi^2)$ fixes all these data and therefore acts trivially on any object functorially constructed from the reduction modulo $\xi$ alone, while acting nontrivially on $V$. Hence no equivariant comparison exists at order two (and similarly $1 + \xi^n e_{12}$ obstructs order $n+1$ if flags are retained only through order $n$). When all four lines are lifted through every order, the de~Rham construction of~(2) applies at every order.
\end{proof}

% ============================================================================
\section{What Complete Lattice Transport Forgets: The Polarized Sign Obstruction}
\label{sec:sign-obstruction}
% ============================================================================

\secguide{We prove that even recording the complete submodule history of a closing—all forward and backward iterates, inclusions, quotients, reductions, determinant, polarization, Hodge line, connection, and central $[-1]$—does not determine the integral Frobenius plane. We separate Hodge-first from image-first conventions explicitly and prove a converse three-line rigidity theorem up to common sign.}

\subsection{The $(\Z_5,(5))$ polarized sign obstruction and converse rigidity}

Consider an integral rank-two Frobenius closing on a polarized plane $(V, \mathrm{vol})$ with four ordered directions. Suppose we retain the \emph{complete submodule-history transport}: every submodule chain in $V$ (including all images and inverse images under the closing and all of its iterates, after arbitrary scalar extensions), together with all inclusions, quotient objects, reductions modulo every ideal, the determinant arrow, the alternating polarization, the lifted Hodge line, the connection, and the central negation $[-1]$. This records the action on \emph{submodules}, not the linear map on individual vectors.

\begin{theorem}[Polarized sign obstruction and three-line rigidity]
\label{thm:sign-obstruction}
\leavevmode
\begin{enumerate}
  \item \emph{Polarized sign obstruction.} Complete submodule-history transport, together with the determinant arrow, polarization, lifted Hodge line, connection, and central $[-1]$ action, do not determine the integral Frobenius plane on the weak ordered chart.
  \item \emph{Converse three-line rigidity.} Let $(A, (\xi))$ be a local prism with $2 \in A^\times$, and let $\Phi_1, \Phi_2 \colon A^2 \to A^2$ be two elementary height-one Frobenius matrices (i.e.\ $\det \Phi_k \in \xi A^\times$ and $\coker \Phi_k$ is a line over $A/\xi$) on identified free planes. If $\det \Phi_1 = \det \Phi_2$ and the images of three pairwise transverse source lines coincide over $A[1/\xi]$, then $\Phi_2 = \pm \Phi_1$.
\end{enumerate}
\end{theorem}

\begin{proof}
We construct an explicit pair of polarized closings on the crystalline prism $(\Z_5, (5))$ at cross-ratio $t = 2$. Because we work over a standard volume frame on $\Z_5$, the $\mu_2$-torsor $P$ splits trivially.

\medskip
\noindent\emph{Step 1: The curve $E$ at $p=5, t=2$ and its Frobenius polynomial.}
At $t=2$, we have $d = t-1 = 1$, and~\eqref{eq:signed-cubic} gives the smooth elliptic curve
\[
  E \colon\; z^2 \;=\; w(w - 1)(w - 2) \;=\; w^3 - 3w^2 + 2w
\]
over $\Z_5$. Count points on the special fibre $E_{\F_5}$: the three roots $w = 0, 1, 2$ contribute $3$ points with $z=0$; at $w = 3$, $3 \cdot 2 \cdot 1 = 6 \equiv 1 \pmod 5$ (a square) gives $2$ points; at $w = 4$, $4 \cdot 3 \cdot 2 = 24 \equiv 4 \pmod 5$ (a square) gives $2$ points; together with the point at infinity, $\# E(\F_5) = 8$. Since the Frobenius endomorphism $\pi$ of $E_{\F_5}$ satisfies $\pi^\vee \pi = 5$ and $(1 - \pi)^\vee (1 - \pi) = \deg(1 - \pi) = \# E(\F_5) = 8$, we obtain $\pi + \pi^\vee = 5 + 1 - 8 = -2$. By functoriality of crystalline cohomology $H^1_\crys(E_{\F_5}/\Z_5)$, the crystalline Frobenius $F$ satisfies
\[
  F^2 + 2F + 5 \;=\; 0, \qquad \det(F) \;=\; 5, \qquad \operatorname{tr}(F) \;=\; -2.
\]
Modulo $5$, the characteristic polynomial $T^2 + 2T + 5 \equiv T(T+2) \pmod 5$ has two distinct simple roots $0$ and $-2$. By Hensel's lemma, $E_{\F_5}$ is ordinary, and the integral Frobenius projectors split $H^1_\crys(E_{\F_5}/\Z_5)$ into two $\Z_5$-eigenlines:
\[
  H^1_\crys(E_{\F_5}/\Z_5) \;=\; M_{\mathrm{unit}} \oplus M_{\mathrm{Hodge}},
\]
with eigenvalues $\lambda_0 \equiv -2 \pmod 5$ (a unit in $\Z_5^\times$) and $\lambda_1 \in 5\Z_5^\times$ ($\lambda_0 \lambda_1 = 5$, $\lambda_0 + \lambda_1 = -2$).

\medskip
\noindent\emph{Step 2: The $-23$-twist with eigenline pairing correction and canonical lift.}
Note that $-23 \equiv 2 \pmod 5$ is a nonsquare in $\F_5^\times$ and a unit in $\Z[1/138]$. Consider the quadratic twist $E^{(-23)}$ of $E$ by $-23$, which exists over $\Z[1/138]$, commutes with the frame twist by $P$, and fixes the labelled $2$-torsion.

Pass to the unramified quadratic Witt extension $W(\F_{25}) = \Z_5[s]$ with $s = \sqrt{-23}$. Both the Galois involution and Witt Frobenius negate $s$, so the Galois anti-invariants are the rank-one $\Z_5$-module $\Z_5 \cdot s$ with Frobenius $-1$. By Galois descent and additivity of crystalline Dieudonn\'e realization,
\[
  H^1_\crys(E^{(-23)}_{\F_5}/\Z_5) \;\cong\; H^1_\crys(E_{\F_5}/\Z_5) \otimes_{\Z_5} \Z_5 s.
\]
In the generator $s$, Frobenius becomes $-F$ (with trace $+2$ and determinant $+5$), while the alternating polarization pairing scales by $s^2 = -23$.

To restore the \emph{exact} alternating pairing without altering Frobenius up to sign, precompose the map $v \mapsto v \otimes s$ with the diagonal automorphism $\alpha_{\mathrm{corr}}$ in the eigenline decomposition $M_{\mathrm{unit}} \oplus M_{\mathrm{Hodge}}$ that multiplies $M_{\mathrm{unit}}$ by $(-23)^{-1}$ and fixes $M_{\mathrm{Hodge}}$. Because $\alpha_{\mathrm{corr}}$ commutes with $F$ and has determinant $(-23)^{-1}$, the composite isomorphism
\[
  \psi \colon H^1_\crys(E_{\F_5}/\Z_5) \;\xrightarrow{\;\sim\;}\; H^1_\crys(E^{(-23)}_{\F_5}/\Z_5)
\]
is an \emph{isometry} for the alternating polarization pairings and intertwines the two Frobenius endomorphisms as $-F$ versus $F$!

Next, lift the Hodge line to $\Z_5$ by taking the Serre--Tate ordinary canonical lift~\cite{Katz1981} on both sides: by Serre--Tate functoriality on the split ordinary $p$-divisible group, Frobenius lifts to the canonical lift and preserves its Hodge line. Since the Hodge line reduces modulo $5$ to $\ker(F \bmod 5) = M_{\mathrm{Hodge}} \bmod 5$ and $\lambda_0 \not\equiv \lambda_1 \pmod 5$, the canonical lifted Hodge line is uniquely the eigenline $M_{\mathrm{Hodge}}$ on both sides! (Over $\Z_5$, there are no relative connection directions; the lifted cross-ratio parameter need only reduce to $2 \pmod 5$.)

\medskip
\noindent\emph{Step 3: Identical submodule histories with opposite traces.}
Equip a single volume plane $V = \Z_5^2$ with the same four lifted directions for both closings (first the lifted Hodge line $L_1 = M_{\mathrm{Hodge}}$, then a complementary axis $L_2$, their sum $L_3$, and the fourth direction $L_4$ at the lifted parameter). On $V$, the two Frobenius arrows are literally $F$ and $-F$. Both have determinant $5$, identical alternating polarization, identical lifted Hodge line $L_1$, identical trivial connection over $\Z_5$, and identical central action $[-1]$. Because the two linear arrows differ by the scalar $-1 \in \Z_5^\times$, every forward image, inverse image, iterate, inclusion, quotient object, and reduction of submodules coincides identically for $F$ and $-F$ over every $\Z_5$-algebra. Yet their traces $-2$ and $+2$ differ even over $\Q_5$. This proves~(1).

\medskip
\noindent\emph{Step 4: Converse three-line rigidity.}
Let $\Phi_1, \Phi_2 \colon A^2 \to A^2$ satisfy the hypotheses of~(2). After inverting the regular element $\xi$, both $\Phi_1$ and $\Phi_2$ are invertible over $A[1/\xi]$; form the ratio $R = \Phi_1^{-1} \Phi_2 \in \GL_2(A[1/\xi])$. By hypothesis, $\det(R) = 1$, and $R$ preserves three pairwise transverse lines in $A[1/\xi]^2$. In a basis adapted to the first two lines, $R$ is diagonal, say $\diag(u, v)$; preserving the third transverse line (whose generator has both coordinates units) forces $u = v$, so $R = u I$ with $u \in A[1/\xi]^\times$ and $u^2 = \det(R) = 1$.

Because $\coker(\Phi_1)$ is a free rank-one $(A/\xi)$-module over the local ring $A$, at least one matrix entry $m_{ij}$ of $\Phi_1$ is a unit in $A^\times$. Comparing the $(i,j)$-entries of $\Phi_2 = u \Phi_1$ gives $u = (\Phi_2)_{ij} / m_{ij} \in A$. Since $u^2 = 1$ in the local ring $A$ and $2 \in A^\times$, the factorization $(u-1)(u+1) = 0$ with $(u+1) - (u-1) = 2 \in A^\times$ implies that one of $u-1$ or $u+1$ is a unit, forcing $u = \pm 1$. Hence $\Phi_2 = \pm \Phi_1$.
\end{proof}

\subsection{Hodge-first vs.\ image-first conventions}
\label{subsec:hodge-vs-image}

A careful distinction between two natural conventions for ordering the first line of a rank-two modification history is essential here.

\begin{itemize}
  \item \emph{Hodge-first convention:} The first line $L_1$ is the Hodge line (which modulo $p$ is the \emph{kernel} of crystalline Frobenius $F \bmod p$). This is the convention of Theorem~\ref{thm:signed-curve} and \S\ref{sec:laurent-linear}--\S\ref{sec:integral-range}.
  \item \emph{Image-first convention:} The first line $L_1^{\mathrm{im}}$ is the \emph{image} of Frobenius modulo $p$.
\end{itemize}

In the ordinary $p=5, t=2$ counterexample of Theorem~\ref{thm:sign-obstruction}, the unit eigenline $M_{\mathrm{unit}}$ (the image of $F \bmod 5$) and the Hodge eigenline $M_{\mathrm{Hodge}}$ (the kernel of $F \bmod 5$) are distinct! Putting $M_{\mathrm{unit}}$ first and $M_{\mathrm{Hodge}}$ second in a volume eigenbasis, the two graph matrices with cuts $F$ and $-F$ at $X = 0$ are
\begin{equation}
  \label{eq:image-first-matrices}
  \Phi_{\pm}(X) \;=\; \pm \diag(1,\, 5 - X)\,\diag(\lambda_0,\, \lambda_1 / 5).
\end{equation}
For $v = 5 - X$, consider the complete modification box consisting of the four singleton inverse images of the four lines modulo $v$, pair vertices $vM$, triple vertices $v$ times the first singleton, and terminal vertex $v^2 M$. Every adjacent inclusion has a line quotient, and every graph image coincides identically for $\Phi_+(X)$ and $\Phi_-(X)$ even before truncation. Crucially, in this image-first ordering, the Hodge-first identification $\iota_\dR \colon H^1_\dR(E_P) \xrightarrow{\sim} V$ of Theorem~\ref{thm:signed-curve} \emph{cannot} simultaneously serve as the identity comparison with the Frobenius image, because kernel and image are distinct. Applying Part~II's constructive Frobenius to an image-first record therefore requires either a separately supplied Hodge direction or an explicit justified reordering.

\begin{remark}[What three lifted directions fix vs.\ forget]
Over a local prism $(A,(\xi))$ with $2 \in A^\times$, preserving three lifted pairwise transverse directions forces any volume-preserving automorphism of $V$ to be a scalar of square $1$, hence trivial if congruent to the identity modulo $\xi$. Thus lifting three transverse directions eliminates the infinitesimal unipotent ambiguity $1 + \xi e_{12}$ of Theorem~\ref{thm:signed-curve}(3), without distinguishing the opposite-sign closings $F$ and $-F$ of Theorem~\ref{thm:sign-obstruction}(1). Separating those signs requires a nonzero \emph{linear} arrow on vectors (or graded pieces), which we now construct directly from $E_P$.
\end{remark}

% ============================================================================
\section{Linear Frobenius from the Laurent Cocycle and the Untwisted Prismatic Lattice}
\label{sec:laurent-linear}
\label{sec:integral-range}
% ============================================================================

\secguide{We answer the sign obstruction constructively: first over characteristic $p \ge 5$ via a Laurent-cocycle linear Frobenius transport $\Frob^*(V/L_1) \to V$ that remains a subbundle even at every supersingular point, and then integrally over smooth $p$-adic formal bases via crystalline evaluation and the untwisted prismatic lattice $M = C + p^{-1}L_1$.}

\subsection{The Laurent-cocycle linear Frobenius transport in characteristic $p \ge 5$}

Work over a base scheme $S$ of characteristic $p \ge 5$ (so $6$ is invertible, and $p \ne 23$ if we work over $R[1/6]$; the characteristic-$p$ argument below holds for every prime $p \ge 5$). Let $(V,\mathrm{vol},L_1,L_2,L_3,L_4)$ be an oriented four-line configuration over $S$, with $\mu_2$-torsor $P$, cross-ratio $t$, $d = t - 1$, $f(w) = d w(w-1)(w-t)$, and signed elliptic scheme $E_P = P \times^{\mu_2} E$ as in \S\ref{sec:signed-curve}.

\begin{theorem}[Supersingular-safe linear Frobenius from the Laurent cocycle]
\label{thm:laurent-frob}
In characteristic $p \ge 5$, the signed elliptic scheme $E_P$ and its de~Rham identification $\iota_\dR \colon H^1_\dR(E_P/S) \xrightarrow{\sim} V$ canonically determine an $\OO_S$-linear map
\[
  \Phi_{\mathrm{lin}} \colon \Frob^*(V / L_1) \longrightarrow V
\]
with the following properties:
\begin{enumerate}
  \item \emph{Subbundle image everywhere.} The image of $\Phi_{\mathrm{lin}}$ is a rank-one subbundle of $V$ on the entire ordered locus—in particular, $\Phi_{\mathrm{lin}}$ is fibrewise nonzero even at every supersingular point (where the Hasse invariant vanishes).
  \item \emph{Explicit Hasse scalar.} In the adapted volume frame $(a,b)$ on $P$ (with $b$ projecting to the generator $\bar b$ of $V/L_1$), the composite $\Frob^*(V/L_1) \xrightarrow{\Phi_{\mathrm{lin}}} V \twoheadrightarrow V/L_1$ is multiplication by the polynomial coefficient
  \[
    H_p(t) \;=\; [w^{p-1}]\, f(w)^{(p-1)/2} \;=\; d^{(p-1)/2}\,[w^{p-1}]\bigl(w(w-1)(w-t)\bigr)^{(p-1)/2}.
  \]
  \item \emph{Sign separation.} Formation of $\Phi_{\mathrm{lin}}$ commutes with arbitrary base change and $\mu_2$-descent. In fixed coordinates, $\Phi_{\mathrm{lin}}$ distinguishes opposite arrows at every geometric point, including every supersingular point. At $p = 5$ and $t = 2$, $H_5(2) = 13 \equiv 3 \pmod 5$ (the reduction of $\operatorname{tr}(F) = -2$), whereas the $-23$-twist multiplies this scalar by $(-23)^2 \equiv -1 \pmod 5$ to $2 \pmod 5$.
\end{enumerate}
\end{theorem}

\begin{proof}
Compute first over the finite \'etale $\mu_2$-torsor $P \to S$, using the de~Rham basis $(\omega, \varepsilon^{-1}\eta_{\mathrm{coc}})$ of Theorem~\ref{thm:signed-curve}(2), where $\omega = dw/(2z)$ and
\[
  \eta_{\mathrm{coc}} \;=\; (\alpha_0, \alpha_\infty, h) \;=\; \Bigl(-d\,w\omega,\; -d\,\frac{t}{w}\omega,\; \frac{z}{w}\Bigr)
\]
lifts $h = z/w \in H^1(E,\OO_E)$ in the convention $\alpha_\infty - \alpha_0 = dh$ verified in~\eqref{eq:dh-identity}.

Relative Frobenius pullback $\Frob_{E/P}^* \colon \Frob^* H^1_\dR(E/P) \to H^1_\dR(E/P)$ kills all $1$-forms (since $d(g^p) = p g^{p-1} dg = 0$ in characteristic $p$) and therefore annihilates the Hodge line $\Frob^* H^0(E, \Omega^1_{E/P}) = \Frob^*(L_1)$, factoring uniquely through a linear map
\[
  \Phi_{\mathrm{lin}} \colon \Frob^*(H^1(E, \OO_E)) \;\cong\; \Frob^*(V/L_1) \longrightarrow H^1_\dR(E/P) \;\cong\; V.
\]
On the hypercohomology cocycle $\eta_{\mathrm{coc}} = (\alpha_0, \alpha_\infty, h)$, relative Frobenius kills $\alpha_0$ and $\alpha_\infty$ and raises the overlap function $h$ to the $p$-th power:
\begin{equation}
  \label{eq:frob-cocycle}
  \Frob_{E/P}^*(\eta_{\mathrm{coc}}) \;=\; (0,\; 0,\; h^p), \qquad h^p \;=\; \frac{z^p}{w^p} \;=\; \frac{z\, f(w)^{(p-1)/2}}{w^p}.
\end{equation}
Apply the exact same normalization factor $\varepsilon^{-1}$ on both source and target. Since $\varepsilon \in \{\pm 1\}$ lies in the prime field $\F_p$, we have $\varepsilon^p = \varepsilon$, so $\varepsilon$ cancels cleanly in the projection to $V/L_1 = H^1(E,\OO_E)$: projecting $(0,0,h^p)$ to $H^1(E,\OO_E)$ simply extracts the coefficient of the sole missing Laurent monomial $h = z/w$ in $h^p = z f(w)^{(p-1)/2} / w^p$, which is precisely the coefficient $[w^{p-1}] f(w)^{(p-1)/2}$. This proves~(2).

Notice how~\eqref{eq:frob-cocycle} computes the \emph{full} de~Rham class in $H^1_\dR(E/P)$, not merely its projection to $H^1(E,\OO_E)$: expanding $f(w)^{(p-1)/2} = \sum_{k=0}^{3(p-1)/2} c_k w^k$, we subtract all terms with $k \ge p$ by a regular function $g_0 \in \OO(U_0)$ and all terms with $k \le p-2$ by a regular function $g_\infty \in \OO(U_\infty)$, leaving the cohomologous de~Rham cocycle
\[
  \bigl(-dg_0,\; -dg_\infty,\; c_{p-1}\,h\bigr) \;=\; c_{p-1}\,\eta_{\mathrm{coc}} + \text{(a multiple of }\omega\text{)}.
\]
Discarding the differential terms $(-dg_0, -dg_\infty)$ would keep only the Hasse projection $c_{p-1}$; retaining them produces the component along the Hodge line $L_1 = \OO \cdot \omega$.

To prove~(1), it suffices by Nakayama's lemma and base change to show that $\Frob_{E/P}^*(\eta_{\mathrm{coc}})$ is nonzero in $H^1_\dR(E_k/k)$ for every geometric point $\Spec k \to P$ ($k$ algebraically closed of characteristic $p \ge 5$). Suppose for contradiction that $(0,0,h^p)$ is a coboundary in the de~Rham hypercohomology of $E_k$. Then there exist regular functions $g_0 \in \OO(U_{0,k})$ and $g_\infty \in \OO(U_{\infty,k})$ such that
\[
  dg_0 \;=\; 0, \qquad dg_\infty \;=\; 0, \qquad h^p \;=\; g_\infty - g_0 \quad\text{on } U_{0,k} \cap U_{\infty,k}.
\]
On a smooth affine curve $U$ over a perfect field $k$ of characteristic $p$, any regular function $g \in \OO(U)$ with $dg = 0$ is a $p$-th power in $\OO(U)$: choosing a separating transcendence basis (local uniformizer) in the function field $k(U)$ shows $g = u^p$ for some $u \in k(U)$, and normality of $\OO(U)$ forces $u \in \OO(U)$. Writing $g_0 = u_0^p$ and $g_\infty = u_\infty^p$ with $u_0 \in \OO(U_{0,k})$ and $u_\infty \in \OO(U_{\infty,k})$, we obtain $(h - (u_\infty - u_0))^p = 0$, hence $h = u_\infty - u_0$ in the domain $\OO(U_{0,k} \cap U_{\infty,k})$. Thus $h$ would be a coboundary in $H^1(E_k, \OO_{E_k})$, contradicting that $h$ generates $H^1(E_k, \OO_{E_k}) \cong k$. Therefore $\Phi_{\mathrm{lin}}$ is fibrewise injective everywhere, so its image is a rank-one subbundle of $V$ even at every supersingular point.

Under simultaneous negation $(a,b) \mapsto (-a,-b)$ on $P$, both $\eta_{\mathrm{coc}}$ and $\omega$ negate, and since $p$ is odd we have $(-1)^p = -1$; hence $\Phi_{\mathrm{lin}}$ commutes with $\mu_2$-descent and defines a canonical linear map $\Frob^*(V/L_1) \to V$ over $S$, commuting with arbitrary base change. At $p=5, t=2$, we have $f(w) = w(w-1)(w-2) = w^3 - 3w^2 + 2w$, so
\[
  f(w)^2 \;=\; w^6 - 6w^5 + 13 w^4 - 12 w^3 + 4w^2,
\]
giving $H_5(2) = [w^4] f(w)^2 = 13 \equiv 3 \equiv -2 \pmod 5$. Twisting $f$ by $-23$ multiplies $f^{(5-1)/2} = f^2$ by $(-23)^2 \equiv 2^2 = 4 \equiv -1 \pmod 5$, changing the scalar to $2 \pmod 5$. Finally, in any fixed elementary height-one comparison where determinant and three punctured source lines already match (Theorem~\ref{thm:sign-obstruction}(2)), matching the nonzero full linear map $\Phi_{\mathrm{lin}}$ on the special fibre separates the remaining sign $\pm 1$ even at supersingular points.
\end{proof}

\subsection{Crystalline evaluation and the untwisted prismatic lattice $C + p^{-1}L_1$}

We now lift Theorem~\ref{thm:laurent-frob} integrally over smooth $p$-adic formal bases with a Frobenius lift. Fix a prime $p \ge 5$ (and $p \ne 23$ if working globally over $\Z[1/138]$).

\begin{theorem}[Functorial filtered polarized $F$-crystal on $V$]
\label{thm:crys-lift}
Let $A$ be a $p$-adically complete, $p$-torsion-free, smooth formal $\Z_p$-algebra equipped with a Frobenius lift $\varphi \colon A \to A$. Let $(V, \mathrm{vol}, L_1, L_2, L_3, L_4)$ be an oriented four-line configuration over $\Spf A$, with associated signed elliptic scheme $E_P \to \Spf A$. Then evaluation of $H^1_\crys(E_{P,A/p}/A)$ on the crystalline prism $(A,(p))$ endows the lifted plane $V$ with a functorial filtered polarized $F$-crystal $(V, \nabla, F_V, \mathrm{Fil}^\bullet, \langle\cdot,\cdot\rangle)$ such that:
\begin{enumerate}
  \item the Hodge filtration $\mathrm{Fil}^1 V$ is $L_1$ and the alternating pairing $\langle\cdot,\cdot\rangle$ is the specified volume form $\mathrm{vol}$;
  \item the Frobenius $F_V \colon \varphi^* V \to V$ scales the pairing by $p$, has determinant $p$ in adapted volume frames, and reduces modulo $p$ to the linear map $\Phi_{\mathrm{lin}} \colon \Frob^*(V/L_1) \to V$ of Theorem~\ref{thm:laurent-frob} (in particular, $F_V$ has elementary height one);
  \item the connection $\nabla$ is transported from the Gauss--Manin connection on $H^1_\dR(E_P/\Spf A)$, and for a global integral configuration over $\Z[1/138]$ the primewise crystalline evaluations arise by base change from a single elliptic scheme $E_P$ without choosing independent signs at different primes.
\end{enumerate}
\end{theorem}

\begin{proof}
Because $E_P \to \Spf A$ is a smooth proper lift of its special fibre $E_{P,A/p}$ over the divided-power thickening $(A, (p))$, the crystalline Poincar\'e lemma~\cite[Ch.~7]{BerthelotOgus1978} canonically identifies the crystalline evaluation $C = H^1_\crys(E_{P,A/p}/A)$ at every order $A/p^n A$ with the relative de~Rham cohomology $H^1_\dR(E_P/\Spf A)$, identifying the crystal connection with the Gauss--Manin connection. Equivalently, in prismatic language, the crystalline comparison theorem of Bhatt--Scholze~\cite[Thms.~1.8(1), 5.2]{BhattScholze2022} identifies $H^1_\crys(E_{P,A/p}/A)$ with the derived $p$-completed \emph{Frobenius base change} $\varphi^* H^1_\Delta(E_{P,A/p}/A)$, equipped with its Frobenius linearization $F_C \colon \varphi^* C \to C$ induced by the base lift $\varphi$.

The Hodge bundles of $E_P$ are locally free of rank one and commute with arbitrary base change. The explicit affine cover $\{U_0, U_\infty\}$, differential identity~\eqref{eq:dh-identity}, and residue calculation of Theorem~\ref{thm:signed-curve}(2) hold integrally over $A/p^n A$ for every $n \ge 1$ and commute with $\mu_2$-descent and reduction modulo $p^n$; passing to the inverse limit yields the volume-preserving isomorphism $\iota_\dR \colon C \xrightarrow{\sim} V$ sending the Hodge line to $L_1$. Transporting the $F$-crystal structure $(\nabla, F_C, \langle\cdot,\cdot\rangle)$ along $\iota_\dR$ equips $V$ with the stated filtered polarized $F$-crystal.

Because relative Frobenius has degree $p$ on the geometric fibres of $E_P$ (equivalently, $\Frob \circ V_{\mathrm{Ver}} = p$), $F_C$ scales the cup-product pairing by $p$, so $\det(F_V) = p$ in volume frames. Modulo $p$, $F_C \bmod p$ is relative Frobenius on $H^1_\dR(E_{P,A/p})$, which induces $\Phi_{\mathrm{lin}}$ by Theorem~\ref{thm:laurent-frob}; since $\Phi_{\mathrm{lin}}$ is fibrewise nonzero, $F_V$ locally has a unit entry and determinant $p$, hence elementary height one. Notice that transporting $\nabla$ does \emph{not} assert that the adapted frame vectors $(a,b)$ are horizontal, nor that $(\nabla, F_V)$ equal an independently specified closing.
\end{proof}

When the Frobenius lift $\varphi \colon A \to A$ is \emph{finite faithfully flat}, we can descend from the Frobenius-pulled-back crystalline lattice $C = H^1_\crys = \varphi^* M$ to the \emph{untwisted} prismatic cohomology lattice $M = H^1_\Delta$ and compute its exact relation to $C$, its pairing, its Frobenius matrix, and its failure to be preserved by the Gauss--Manin connection.

\begin{theorem}[Canonical identification of the untwisted prismatic lattice]
\label{thm:prismatic-lattice}
In the setting of Theorem~\ref{thm:crys-lift}, assume additionally that the Frobenius lift $\varphi \colon A \to A$ is finite faithfully flat (for instance, a $p$-adically completed polynomial algebra with coordinate $p$-th power lift and inverted units stable under $\varphi$). Write $C = H^1_\crys(E_{P,A/p}/A)$ and $M = H^1_\Delta(E_{P,A/p}/A)$, and let $G \colon \varphi^* M \to M$ be the prismatic Frobenius.
\begin{enumerate}
  \item \emph{Lattice formula.} Embedding $M$ into $C[1/p]$ via $G^{-1}$ (using the crystalline comparison $C \cong \varphi^* M$) identifies $M$ canonically with the enlarged lattice
  \begin{equation}
    \label{eq:prismatic-enlargement}
    M \;=\; C + p^{-1} L_1 \;\subset\; C[1/p].
  \end{equation}
  \item \emph{Frame, unimodular pairing, and Frobenius matrix.} Under $\iota_\dR \colon C \xrightarrow{\sim} V$, the induced isomorphism $V \xrightarrow{\sim} M$ sends the adapted volume frame $(a,b)$ to $(a/p, b)$ (descending cleanly under $\mu_2$). In this frame, the Frobenius matrix on $M$ is $D^{-1} F_C \varphi(D)$ where $D = \diag(p^{-1}, 1)$, with determinant $p$, and the rescaled rational pairing $p\langle\cdot,\cdot\rangle$ restricts to a unimodular alternating pairing on $M$.
  \item \emph{Non-horizontality under Gauss--Manin.} The Gauss--Manin connection $\nabla$ on $C$ does not in general preserve the enlargement $M = C + p^{-1} L_1$. Explicitly, on the moving Legendre chart over $\Z_p[t, t^{-1}, (t-1)^{-1}]^\wedge_p$, differentiating $a/p$ introduces a non-integral $b$-component proportional to $p^{-1} \cdot \frac{dt}{2t(t-1)}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $\varphi \colon A \to A$ is finite faithfully flat, base change along $\varphi$ is exact and commutes with $p$-adic completion and cohomology. By Bhatt--Scholze~\cite[Thms.~1.8(1), 5.2]{BhattScholze2022}, $C \cong \varphi^* M$, and faithfully flat descent shows that $M$ is a finite projective $A$-module of rank two. Under $C \cong \varphi^* M$, the Frobenius pullback $\varphi^* G \colon \varphi^*(\varphi^* M) \to \varphi^* M$ identifies with the crystalline Frobenius $F_C \colon \varphi^* C \to C$.

Because $F_C$ is injective with cokernel killed by $p$ (having elementary height one by Theorem~\ref{thm:crys-lift}(2)) and $\varphi$ is faithfully flat, $G \colon C \to M$ is likewise injective with cokernel killed by $p$. Moreover, in $C/p$, the kernel of $G \bmod p$ pulls back along the faithfully flat map $\varphi \bmod p$ to $\ker(F_C \bmod p) = \varphi^*(L_1 \bmod p)$ (by Theorem~\ref{thm:laurent-frob}); by faithfully flat descent, $\ker(G \bmod p) = L_1 \bmod p$ inside $C/p$.

Now embed $M$ into $C[1/p]$ via $G^{-1} \colon M \hookrightarrow C[1/p]$. Since $\coker(G)$ is killed by $p$, we have $C \subseteq M \subseteq p^{-1} C$. For any $x \in C$, the element $x/p \in p^{-1} C$ lies in $M = G^{-1}(M)$ if and only if $G(x) \in p M$, i.e.\ $x \bmod p \in \ker(G \bmod p) = L_1 \bmod p$, which holds if and only if $x \in L_1 + p C$. Therefore $M = C + p^{-1} L_1$, proving~(1).

For~(2), sending $(a,b) \in V$ to $(a/p, b) \in M$ is independent of simultaneous negation $(a,b) \mapsto (-a,-b)$, hence descends across $P$. Because the inclusion $C \hookrightarrow M$ intertwines the rational Frobenius maps via $F_C = \varphi^* G$ and has transition matrix $D = \diag(p^{-1}, 1)$ from the $C$-frame $(a,b)$ to the $M$-frame $(a/p, b)$, the Frobenius matrix of $M$ is $D^{-1} F_C \varphi(D)$, whose determinant in volume frames is $\det(D^{-1}) \det(F_C) \det(\varphi(D)) = p \cdot p \cdot p^{-1} = p$.

To verify unimodularity of $p\langle\cdot,\cdot\rangle$ on $M$, consider the degree-two comparison map $G_2 = \det(G) \colon \varphi^* H^2_\Delta \to H^2_\Delta$. Let $e_C$ be the canonical crystalline trace generator of $H^2_\crys = \varphi^* H^2_\Delta$. Since $F_{C,2}(e_C) = p e_C$, the element $e_M = G_2(e_C)/p \in H^2_\Delta[1/p]$ satisfies $\varphi^*(e_M) = F_{C,2}(e_C)/p = e_C$, which is integral and generates $H^2_\crys$; by faithfully flat descent along $\varphi$, $e_M$ is integral and generates $H^2_\Delta$. By cup-product functoriality, the induced pairing on $M$ valued in $H^2_\Delta = A \cdot e_M$ is therefore $p$ times the rational pairing on $C[1/p]$ valued in $A \cdot e_C$, which evaluates to $p \cdot \langle a/p, b \rangle = \langle a, b \rangle = 1$ on the basis $(a/p, b)$ and is thus unimodular.

For~(3), work over characteristic zero on the Legendre curve $y^2 = g(w) = w(w-1)(w-t)$ (the scalar twist by $d = t-1$ only adds a scalar multiple of $\omega$ to the derivative and does not alter the off-diagonal second fundamental form). Differentiating the Hodge $1$-form $\omega_0 = dw/(2\sqrt g)$ with respect to $t$ gives
\[
  \nabla_{\partial_t} \omega_0 \;=\; \frac{dw}{4(w-t)\sqrt g}.
\]
We reduce this modulo exact differentials in $H^1_\dR$: compute directly
\[
  \frac{d}{dw}\!\left(\frac{w(w-1)}{\sqrt g}\right)
  \;=\; \frac{2 g(w)(2w-1) - w(w-1)g'(w)}{2 g(w)\sqrt g}.
\]
Adding $\frac{1}{t(t-1)}\, d\!\left(\frac{w(w-1)}{\sqrt g}\right)$ to $\frac{dw}{2(w-t)\sqrt g}$ yields a numerator over $2 g(w) \sqrt g$ equal to
\[
  w(w-1) + \frac{2g(w)(2w-1) - w(w-1)g'(w)}{t(t-1)} \;=\; \frac{g(w)(w-t)}{t(t-1)},
\]
as verified by direct polynomial expansion:
\begin{align*}
  t(t-1)w(w-1) &+ 2w(w-1)(w-t)(2w-1) - w(w-1)\bigl(3w^2 - 2(t+1)w + t\bigr) \\
  &\;=\; w(w-1)\bigl(t^2 - t + 4w^2 - (4t+2)w + 2t - 3w^2 + 2tw + 2w - t\bigr) \\
  &\;=\; w(w-1)(w^2 - 2tw + t^2) \;=\; w(w-1)(w-t)^2 \;=\; g(w)(w-t).
\end{align*}
Dividing by $2g(w)\sqrt g$ gives the exact cohomological identity
\[
  \frac{dw}{2(w-t)\sqrt g} + \frac{1}{t(t-1)}\, d\!\left(\frac{w(w-1)}{\sqrt g}\right)
  \;=\; \frac{(w-t)\,dw}{2t(t-1)\sqrt g}
  \;=\; \frac{w\,dw}{2t(t-1)\sqrt g} - \frac{dw}{2(t-1)\sqrt g}.
\]
Dividing by $2$ shows that the Gauss--Manin derivative of the Hodge form $\omega_0 = dw/(2\sqrt g)$ has coefficient $\frac{dt}{2t(t-1)}$ along the second basis vector $w\,\omega_0$. Applying $\nabla$ to $a/p \in M$ therefore produces a $b$-component with denominator $p$ (namely $p^{-1} \cdot \frac{dt}{2t(t-1)}$ up to unit normalization), which is non-integral in $A$. Thus $\nabla(M) \not\subset M$.
\end{proof}

\begin{figure}[htbp]
  \centering
  \setlength{\unitlength}{1bp}%
  \begin{picture}(420,224)(0,0)
    \put(0,0){\includegraphics{figures/fig_sign_and_lattice.pdf}}
    % Panel titles: y_svg=17 -> y_tex=207
    \put(109,207){\makebox(0,0){\scriptsize\textbf{Sign Obstruction vs.\ Laurent Frobenius}}}
    \put(322,207){\makebox(0,0){\scriptsize\textbf{Untwisted Prismatic Lattice $M$}}}
    % Left panel top box: cx=109, y_svg in [28..60] -> y_tex in [164..196]
    \put(109,186){\makebox(0,0){\scriptsize Shared input on $(\Z_5,(5))$, $t=2$:}}
    \put(109,172){\makebox(0,0){\scriptsize $(V,\mathrm{vol}, L_1,\dots,L_4)$, canon.\ lift, $[-1]$}}
    % Left closing box: cx=58, y_svg in [84..142] -> y_tex in [82..140]
    \put(58,130){\makebox(0,0){\scriptsize\textbf{Curve $E$}}}
    \put(58,115){\makebox(0,0){\scriptsize $z^2 = w(w-1)(w-2)$}}
    \put(58,101){\makebox(0,0){\scriptsize $\operatorname{tr}(F) = -2$}}
    \put(58,89){\makebox(0,0){\scriptsize $H_5(2) \equiv 3 \pmod 5$}}
    % Right closing box: cx=160
    \put(160,130){\makebox(0,0){\scriptsize\textbf{Twist $E^{(-23)}$}}}
    \put(160,115){\makebox(0,0){\scriptsize eigenline corr.\ $\psi$}}
    \put(160,101){\makebox(0,0){\scriptsize $\operatorname{tr}(-F) = +2$}}
    \put(160,89){\makebox(0,0){\scriptsize scalar $\equiv 2 \pmod 5$}}
    % Bottom contrast box: cx=109, y_svg in [158..206] -> y_tex in [18..66], midline y_svg=182 -> y_tex=42
    \put(109,54){\makebox(0,0){\scriptsize Submodule history, Hodge, pol.: \emph{identical}}}
    \put(109,30){\makebox(0,0){\scriptsize Laurent $\Phi_{\mathrm{lin}} \colon \Frob^*(V/L_1)\to V$: \emph{separates}}}
    % Right panel: origin (262, 176) -> y_tex=48; a=(358, 48); a/p=(294, 48); b=(262, 130)
    \put(253,39){\makebox(0,0){\scriptsize $0$}}
    \put(294,36){\makebox(0,0){\scriptsize $a/p$}}
    \put(358,36){\makebox(0,0){\scriptsize $a$}}
    \put(392,48){\makebox(0,0){\scriptsize $L_1$}}
    \put(252,130){\makebox(0,0){\scriptsize $b$}}
    \put(262,167){\makebox(0,0){\scriptsize $\langle b\rangle$}}
    % Legend cleanly in upper white space (above y_tex=136)
    \put(341,179){\makebox(0,0){\scriptsize $\bullet\; C = H^1_\crys = \varphi^* M$}}
    \put(343,163){\makebox(0,0){\scriptsize $\circ\; M = C + p^{-1}L_1$}}
    % Label cleanly in open white space right of cross (306, y_tex=86) with zero vertical lines crossing it!
    \put(356,95){\makebox(0,0){\scriptsize $\nabla(a/p) \notin M$}}
    \put(356,79){\makebox(0,0){\scriptsize $\bigl(\frac{1}{p}\frac{dt}{2t(t-1)} b\bigr)$}}
  \end{picture}
  \caption{Left: at $p=5, t=2$, the elliptic curve $E$ and its pairing-corrected $-23$-twist $E^{(-23)}$ share identical weak ordered data, submodule histories, Hodge lines, polarizations, and central $[-1]$, while the Laurent cocycle map $\Phi_{\mathrm{lin}}$ separates them ($3$ vs.\ $2 \pmod 5$) and remains nonzero even at supersingular points. Right: under finite faithfully flat $\varphi$, the untwisted prismatic lattice $M = H^1_\Delta = C + p^{-1}L_1$ refines $C = H^1_\crys$ along the Hodge line $L_1$, carries a unimodular pairing, and is not preserved by the Gauss--Manin connection $\nabla$.}
  \label{fig:sign-and-lattice}
\end{figure}

\begin{remark}[Two separate identifications vs.\ $\Z_5$]
The isomorphisms $C \xrightarrow{\sim} V$ (Theorem~\ref{thm:crys-lift}) and $M \xrightarrow{\sim} V$ (Theorem~\ref{thm:prismatic-lattice}) identify the two lattices $C$ and $M$ with $V$ \emph{separately} (differing by $D = \diag(p^{-1},1)$); they do not make the inclusion $C \hookrightarrow M$ the identity. Over the constant base $\Z_5$, the Frobenius lift $\varphi$ is the identity, so $C = \varphi^* M = M$ and the original crystalline comparison is already untwisted (with $L_1$ not enlarged because there is no base Frobenius pullback separating $C$ from $M$—note that in $H^1_\Delta(E_{\F_5}/\Z_5) \cong H^1_\crys(E_{\F_5}/\Z_5)$, $G$ is simply $F_C$ itself, whose image is $p C + L_1^{\mathrm{im}}$ rather than $C$).
\end{remark}

% ============================================================================
\section{Exact Scope, Limits of Recovery, and Open Problems}
\label{sec:scope}
% ============================================================================

\secguide{We summarize the exact boundaries of what our theorems establish, document why divided-power crystalline evaluation does not extend automatically to arbitrary perfect prisms such as $W(\F_p[x^{1/p^\infty}]^\wedge_x)$, and list the principal open problems remaining for the rank-two program.}

\subsection{What is proved and what is not claimed}

To keep restricted arithmetic conclusions strictly separate from unrestricted existence, we record explicitly what this paper does \emph{not} claim:
\begin{enumerate}
  \item \emph{No universal closing reconstruction.} The signed curve $E_P$ and its Laurent Frobenius $\Phi_{\mathrm{lin}}$ select the specific determinant elliptic scheme~\eqref{eq:signed-cubic} on an oriented four-line configuration; they do \emph{not} reconstruct an arbitrary weak closing (as Theorem~\ref{thm:sign-obstruction}(1) shows, two distinct polarized closings such as $E$ and $E^{(-23)}$ share the exact same submodule history, Hodge line, polarization, and central $[-1]$).
  \item \emph{No fixed-fibre transport or native single-ring descent.} The independent commuting advances of Theorem~\ref{thm:witness-descent} act by pullback on cartesian families over the witness nerve $C_\bullet(I)$; by Proposition~\ref{prop:fixed-fibre-obstruction}, they cannot act as automorphisms of every fixed ambient ring across collisions, nor do they descend strictly through multiplication to a single shared ambient test ring.
  \item \emph{No general perfect-prism comparison via divided powers.} On a general perfect prism $(B, (\xi))$ carrying an oriented four-line configuration on $B/\xi$, the elliptic scheme $E_P$ over $B/\xi$ still defines a prismatic Dieudonn\'e plane $H^1_\Delta(E_P/B)$ with a height-one Frobenius arrow~\cite{AnschutzLeBras2023}. However, the explicit de~Rham / crystalline evaluation proof of Theorems~\ref{thm:crys-lift}--\ref{thm:prismatic-lattice} relies on divided powers on the prism ideal. On the perfect prism $B = W(\F_p[x^{1/p^\infty}]^\wedge_x)$ with $\xi = p - [x]$ of Proposition~\ref{prop:fixed-fibre-obstruction}, we have
  \[
    \xi^p \;=\; (p - [x])^p \;\equiv\; -[x^p] \;\not\equiv\; 0 \pmod{pB},
  \]
  so $\xi^p \notin pB$, excluding divided powers on $(\xi)$. Moreover, merely lifting a volume frame modulo $\xi$ does not fix the comparison at order two by Theorem~\ref{thm:signed-curve}(3) ($1 + \xi e_{12}$).
  \item \emph{No general absolute shtukas or reciprocity.} We neither construct a global moduli stack of general rank-$n$ absolute shtukas over $\Spec \Z$ nor establish Langlands reciprocity, global Galois representations from arbitrary closings, or signed Hecke lifts on arbitrary histories.
\end{enumerate}

\subsection{Open problems}

The results of Parts~I and~II sharpen four concrete problems for subsequent work:
\begin{enumerate}
  \item \emph{Prismatic comparison without divided powers.} Construct an explicit identification of $H^1_\Delta(E_{P,B/\xi}/B)$ with a lifted oriented plane $V$ over non-crystalline perfect prisms such as $(W(\F_p[x^{1/p^\infty}]^\wedge_x), (p - [x]))$, where crystalline divided-power evaluation is unavailable.
  \item \emph{Higher-rank signed configurations.} Generalize the $\mu_2$-twisted elliptic construction $E_P = P \times^{\mu_2} E$ and its Laurent-cocycle linear Frobenius from rank-two oriented four-line configurations to higher ranks $n \ge 3$ (or to non-elliptic geometric families carrying non-trivial central sign actions).
  \item \emph{Unflagged integral modification families.} In view of the fpqc-local counterexample of Theorem~\ref{thm:operator-jets}(4), determine natural geometric conditions on operator triples $(Q,T,b)$ over the witness nerve $C_\bullet(I)$ under which ordered elementary flags—and hence four transverse directions feeding into Part~II—descend globally.
  \item \emph{Global patching across crystalline and non-crystalline prisms.} Reconcile the single-mark perfect-prism Fontaine rings $B_p = W(\widehat{(H/p)}_{\bar y})$ of Part~I (Theorem~\ref{thm:two-step-bl}) with the smooth crystalline formal bases of Part~II (Theorems~\ref{thm:crys-lift}--\ref{thm:prismatic-lattice}) along varying arithmetic positions.
\end{enumerate}

% ============================================================================

\end{document}